\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\PR}{PR}
\DeclareMathOperator{\CR}{CR}
\DeclareMathOperator{\MRk}{MR}
\DeclareMathOperator{\SR}{SR}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\row}{row}

\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cU}{\mathcal{U}}

\title[Super-Logarithmic Gaps and Multilinear Partition Rank]{Super-Logarithmic Gaps for Non-Commutative Rank,\\
Dimension-Dependent Bounds, and Tightness of the\\
Multilinear Partition-Rank Constant $2^d$}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We study the gap between commutative rank and non-commutative rank for linear matrix spaces, together with its multilinear extension to matrices of multilinear forms introduced by Moshkovitz and Zhu. Using a multilinear Kronecker blow-up inequality and a combinatorial proof that Landsberg's integer Toeplitz blow-up is unitriangular up to permutation, we show that the $d$-fold Kronecker product of the Derksen--Makam exterior spaces achieves partition-to-commutative rank ratio $\PR_F(M)/\CR(M) = ((2p+1)/(p+1))^d \to 2^d$ over every field $F$; this settles the tightness of the constant $2^d$ for all $d \ge 1$. For linear matrix spaces $L$ of commutative rank $r$, let $M(r)$ be the maximum non-commutative rank $\ncrk(L)$ over all fields. We determine $M(r)$ exactly for $r \le 8$, prove $\ncrk(L) \le 2r - \lfloor(\log_2 r)/3\rfloor - 2$ for $r \ge 7$, and develop a two-level bootstrap pushing the defect $\Delta(r) = 2r - M(r)$ to $\Omega_K(\prod_{j=1}^K \log^{(j)} r)$ for every fixed $K \ge 1$. A filtration lemma shows that minimal compression size is invariant under arbitrary field extensions. Hence matching super-logarithmic gains hold for order-$3$ slice rank over every field, and for multilinear partition rank ($d \ge 2$) over infinite fields or whenever max-rank $\MRk_F(M)$ equals $\CR(M)$. Finally, writing $\alpha_F(m) := \sup_{\dim_F(L) \le m} \ncrk(L)/\crk(L)$, we prove $\alpha_F(3) = \frac{3}{2}$, a sharp column-space bound $d_Q \le 3(2\crk(Q) - \ncrk(Q))$ for $3$-dimensional spaces $Q$, and $\alpha_F(4) \le \frac{5}{3}$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Throughout this paper, $F$ denotes an arbitrary field (of arbitrary characteristic, finite or infinite, perfect or imperfect) with algebraic closure $\overline{F}$. Let $d \ge 0$ be an integer, and let $x_1 = (x_{1,1}, \dots, x_{1,n_1}), \dots, x_d = (x_{d,1}, \dots, x_{d,n_d})$ be $d$ disjoint collections of commuting indeterminates. For any subset $S \subseteq [d] := \{1, \dots, d\}$, write $\cM_S$ for the $F$-vector space of multilinear polynomials over $F$ individually linear in $(x_i)_{i \in S}$, with $\cM_\emptyset := F$, and set $\cM_d := \cM_{[d]}$.

Following Moshkovitz and Zhu~\cite{MZ26}, an \emph{$\cM_d$-matrix} is an $a \times b$ matrix $M(x_1, \dots, x_d)$ with entries in $\cM_d$. Three rank parameters are attached to $M$:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item the \emph{max-rank} $\MRk_F(M) := \max_{p \in \prod_{i=1}^d F^{n_i}} \rank_F M(p)$;
  \item the \emph{commutative rank} $\CR(M) := \rank_{F(x_1, \dots, x_d)} M(x_1, \dots, x_d)$, which is invariant under base-field extensions;
  \item the \emph{partition rank} $\PR_F(M)$, defined as the least integer $R$ for which $M$ is a sum of $R$ outer products $u((x_i)_{i \in S})\, v((x_i)_{i \in [d] \setminus S})^T$ with $S \subseteq [d]$ allowed to vary across summands, $u \in \cM_S^a$, and $v \in \cM_{[d] \setminus S}^b$.
\end{itemize}
Clearly $\MRk_F(M) \le \CR(M) \le \PR_F(M)$. When $d = 1$, an $\cM_1$-matrix $M(x_1)$ corresponds to a linear subspace of matrices $L \subseteq \Mat_{a \times b}(F)$ with commutative rank $\crk(L) := \CR(M) = \max_{A \in L \otimes_F \overline{F}} \rank(A)$. Over a field extension $K/F$, a \emph{$(p, q)$-compression} of $L_K := L \otimes_F K$ consists of subspaces $U \subseteq K^b$ of codimension $q$ and $W \subseteq (K^a)^\vee$ of codimension $p$ such that $W(A(U)) = 0$ for all $A \in L_K$; equivalently, in adapted $K$-bases, $L_K$ has an $(a - p) \times (b - q)$ zero submatrix. Write $\ncrk_K(L)$ for the minimum compression size $p + q$ over $K$, and set $\ncrk(L) := \ncrk_{\overline{F}}(L)$. By Fortin and Reutenauer~\cite[Theorem~1]{FR04} and~\cite[Fact~6.1]{MZ26}, $\PR_F(M) = \ncrk_F(L)$ coincides with the non-commutative rank over the free skew field.

Using Flanders's lemma~\cite{Fla62}, Fortin and Reutenauer~\cite[Corollary~2]{FR04} observed that $\ncrk(L) \le 2\crk(L)$ over sufficiently large fields (reproved over all fields without field-size restrictions in~\cite[Corollary~1.3]{MZ26}). Derksen and Makam~\cite[Proposition~1.11]{DM18} proved the strict inequality $\ncrk(L) \le 2\crk(L) - 1$ for $\crk(L) \ge 1$ and constructed the exterior-multiplication spaces $X(p, 2p+1)$ with $\ncrk/\crk = (2p+1)/(p+1) \to 2$ (initially in characteristic $0$ via Landsberg~\cite{Lan15}, and in arbitrary characteristic in~\cite{DM17b}). In our earlier work~\cite{Tom26b}, we refined the upper bound to $\ncrk(L) \le 2r - s_2(r)$ in terms of the binary digit sum $s_2(r)$ (together with $r = 4 \implies \ncrk(L) \le 6$), which still leaves a constant defect $2r - \ncrk(L) \le 2$ along powers of two $r = 2^k$. For general degrees $d \ge 0$, Moshkovitz and Zhu~\cite[Theorem~1.1]{MZ26} proved
\[
  \PR_F(M) \le \bigl(2^d + O_d(|F|^{-1})\bigr)\,\CR(M)
\]
(interpreting $1/|F| = 0$ when $F$ is infinite) and noted~\cite[p.~2]{MZ26} that while the constant $2^d$ is tight for $d \le 1$ by~\cite{DM18}, its tightness for $d \ge 2$ remained open.

In this paper we establish the tightness of $2^d$ for every $d \ge 1$ and every field $F$, improve the upper bound on non-commutative rank below $2r$ by a super-logarithmic defect exceeding every finite product of iterated logarithms (with matching gains for order-$3$ slice rank and multilinear partition rank), determine exact maximum values of $\ncrk(L)$ for $r \le 8$, and prove dimension-dependent bounds for matrix spaces of small dimension.

\subsection{Main results}

Our first theorem shows that the constant $2^d$ in~\cite[Theorem~1.1]{MZ26} is tight for all degrees $d \ge 1$ over every field $F$. The proof combines parts~(1) and~(3) below.

\begin{theorem}\label{thm:tight-2d}
Let $F$ be any field and let $d \ge 1$ be an integer.
\begin{enumerate}[label=(\arabic*)]
  \item Let $M(x_1, \dots, x_d)$ be an $a \times b$ $\cM_d$-matrix over $F$. For each mode $i \in [d]$, choose an integer $k_i \ge 1$ and an $F$-linear map $\phi_i : \cM_{\{i\}} \to \Mat_{k_i \times k_i}(F)$ sending each indeterminate $x_{i, j}$ to a matrix $T_{i, j} \in \Mat_{k_i \times k_i}(F)$. Set $K := \prod_{i=1}^d k_i$ and define the $F$-linear map $\Phi : \cM_d \to \Mat_{K \times K}(F)$ on monomials by
  \[
    \Phi\!\left(\prod_{i=1}^d x_{i, j_i}\right) := T_{1, j_1} \otimes T_{2, j_2} \otimes \dots \otimes T_{d, j_d},
  \]
  applied entrywise to $M$ to produce an $(a K) \times (b K)$ matrix $\Phi(M)$ over $F$. Then
  \[
    \PR_F(M) \ge \frac{\rank_F(\Phi(M))}{\prod_{i=1}^d k_i}.
  \]
  \item For each integer $p \ge 1$, let $X(p, 2p+1)(v) : \Lambda^p F^{2p+1} \to \Lambda^{p+1} F^{2p+1}$ ($w \mapsto v \wedge w$) be the $\binom{2p+1}{p} \times \binom{2p+1}{p}$ exterior-multiplication linear matrix, and define the $d$-fold Kronecker product $\cM_d$-matrix
  \[
    M_{p, d}(x_1, \dots, x_d) := X(p, 2p+1)(x_1) \otimes X(p, 2p+1)(x_2) \otimes \dots \otimes X(p, 2p+1)(x_d).
  \]
  Then over $F$,
  \[
    \MRk_F(M_{p, d}) = \CR(M_{p, d}) = \binom{2p}{p}^{\!d}, \qquad \PR_F(M_{p, d}) = \binom{2p+1}{p}^{\!d},
  \]
  so $\PR_F(M_{p, d})/\CR(M_{p, d}) = \PR_F(M_{p, d})/\MRk_F(M_{p, d}) = ((2p+1)/(p+1))^d \to 2^d$ as $p \to \infty$. Consequently, for every infinite field $F$,
  \[
    \sup_{M \neq 0\text{ }\cM_d\text{-matrix over }F} \frac{\PR_F(M)}{\CR(M)} = 2^d,
  \]
  and over every finite field $F$ the supremum is at least $2^d$.
  \item For every integer $p \ge 1$, let $S_r \in \Mat_{(p+1) \times (p+1)}(\Z)$ ($-p \le r \le p$) be the Toeplitz shift matrix with $(S_r)_{j, c} = \mathbf{1}_{\{j - c = r\}}$ ($1 \le j, c \le p + 1$), and set
  \[
    B_p := \sum_{r = -p}^{p} L_{e_{p+1+r}} \otimes S_r \in \Mat_{N_p \times N_p}(\Z), \qquad N_p := (p + 1)\binom{2p+1}{p},
  \]
  where $L_{e_v} := X(p, 2p+1)(e_v)$ in the standard bases of $\Lambda^p \Z^{2p+1}$ and $\Lambda^{p+1} \Z^{2p+1}$. Then $B_p$ is permutation-equivalent over $\Z$ to an upper-triangular matrix with every diagonal entry equal to $\pm 1$; in particular $\det_{\Z}(B_p) = \pm 1$ and $B_p$ is invertible over every field $F$.
\end{enumerate}
\end{theorem}

Invertibility of $B_p$ over arbitrary fields was established earlier by Derksen and Makam~\cite[Proposition~1.8]{DM17b} using an inductive argument showing that a distinguished monomial occurs uniquely in the determinant expansion. Theorem~\ref{thm:tight-2d}(3) gives a short combinatorial proof: using an explicit bijection and an acyclic dependency graph, we permute $B_p$ directly into a unitriangular integer matrix.

For an order-$3$ tensor $T \in F^{a \times b \times c}$, its \emph{slice rank} $\SR_F(T)$ over $F$ is the least number of rank-$1$ slices (tensors of the form $u \otimes M$ along any of the three modes) whose sum is $T$; writing $M(x) := \sum_{i=1}^a x_i T_{i,\cdot,\cdot}$ for its slice-matrix pencil, any $(p, q)$-compression of $M$ over $F$ covers $T$ by $p + q$ slices, so $\SR_F(T) \le \ncrk_F(M)$. Define the iterated base-$2$ logarithm by $\log_2^{(0)}(x) := x$ and $\log_2^{(j+1)}(x) := \log_2(\log_2^{(j)}(x))$ ($j \ge 0$), the base-$2$ power tower by $T_0 := 1$ and $T_{k+1} := 2^{T_k}$ ($T_1 = 2, T_2 = 4, T_3 = 16, T_4 = 65536, T_5 = 2^{65536}, \dots$), and $\log_2^*(r) := \min\{m \ge 0 : \log_2^{(m)}(r) \le 1\}$.

Our second theorem concerns $M(r) := \max_{\crk(L) = r} \ncrk(L)$, taken over all fields and matrix formats. We determine $M(r)$ for $r \le 8$ and show $M(12) \le 21$. From $r = 7$ on, the defect below $2r$ grows, first logarithmically and then, by bootstrapping, as $\Omega_K(\prod_{j=1}^K \log_2^{(j)} r)$. Lemma~\ref{lem:field-invariance} carries every bound over to slice rank.

\begin{theorem}\label{thm:log-gap}
Set $M(r) := \max_{\crk(L) = r} \ncrk(L)$ over all fields and matrix formats, and define the defect $\Delta(r) := 2r - M(r)$ for $r \ge 1$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Exact values through $r = 8$ and $M(12) \le 21$.)} In every characteristic, $M(5) = 7$, $M(8) = 13$, and $M(12) \le 21$. Consequently,
  \[
    \bigl(M(0), M(1), M(2), M(3), M(4), M(5), M(6), M(7), M(8)\bigr) = (0, 1, 3, 4, 6, 7, 10, 11, 13),
  \]
  and the recursive upper bound $H_{12}$ defined by $H_{12}(0) = 0$, $H_{12}(4) = 6$, $H_{12}(5) = 7$, $H_{12}(8) = 13$, $H_{12}(12) = 21$, and $H_{12}(r) = r + H_{12}(\lfloor r/2 \rfloor)$ otherwise satisfies
  \[
    M(r) \le H_{12}(r) = 2r - s_2(r) - I(r; 4, 6) - I(r; 8, 9) - I(r; 12, 13) \qquad (\forall\, r \ge 1),
  \]
  where $s_2(r)$ is the binary digit sum of $r$ and $I(r; a, b) := \mathbf{1}_{\{\exists\, t \ge 0:\; a \cdot 2^t \le r < b \cdot 2^t\}}$. In particular, $\Delta(r) \ge 3$ for every $r \ge 7$, and the threshold $r = 7$ is exact.
  \item \emph{(Explicit logarithmic bound from $r = 7$.)} If integers $D \ge 1$ and $r_0 \ge 1$ satisfy $\Delta(t) \ge D$ for every $t \ge r_0$, then $\Delta(r) \ge D + 1$ for every integer
  \[
    r \ge R_{\mathrm{next}}(D, r_0) := 2\,\max\bigl(D + 1,\;\; 2 r_0 + 2 D,\;\; 4 r_0 + D - 2\bigr).
  \]
  Hence for every field $F$ and every linear subspace $L \subseteq \Mat_{c \times b}(F)$ with $r := \crk(L) \ge 1$,
  \[
    \PR_F(L) = \ncrk_F(L) = \ncrk(L) \le 2r - \left\lfloor \frac{\log_2 r}{3} \right\rfloor - 1 - \mathbf{1}_{\{r \ge 7\}}.
  \]
  \item \emph{(Super-logarithmic bootstrap.)} Define $R_1 := 2^{64}$, $R_{K+1} := 2^{32 R_K}$ ($K \ge 1$), and $c_K := \frac{1}{3} \cdot 48^{-(K-1)}$. For every integer $K \ge 1$ and every integer $r \ge R_K$ (in particular every $r \ge T_{K+4}$),
  \[
    \Delta(r) \ge c_K \prod_{j=1}^{K} \log_2^{(j)} r.
  \]
  Consequently, $\Delta(r)/\log r \to \infty$ as $r \to \infty$, and for every integer $r > T_5 = 2^{65536}$,
  \[
    \Delta(r) \ge \frac{1}{3} \cdot 48^{-(\log_2^* r - 6)} \prod_{j=1}^{\log_2^* r - 5} \log_2^{(j)} r,
  \]
  where every factor $\log_2^{(j)}(r)/48$ ($1 \le j \le \log_2^* r - 5$) strictly exceeds $1365$.
  \item \emph{(Order-$3$ slice rank over arbitrary fields.)} For every field $F$ and every $3$-tensor $T \in F^{a \times b \times c}$ with $r := \max_{x \in \overline{F}^a} \rank M(x) \ge 1$,
  \[
    \SR_F(T) \le 2r - \Delta(r) \le \min\!\left(H_{12}(r),\;\; 2r - \left\lfloor \frac{\log_2 r}{3} \right\rfloor - 1 - \mathbf{1}_{\{r \ge 7\}}\right),
  \]
  and $\SR_F(T) \le 2r - c_K \prod_{j=1}^K \log_2^{(j)} r$ whenever $r \ge R_K$.
\end{enumerate}
\end{theorem}

Part~(1) answers the first open question of~\cite{Tom26b} ($M(5) = 7$) and extends the exact table to $r = 8$; parts~(2) and~(3) are proved in Section~\ref{sec:log-gap}.

Combining formal power-series Schur complements with Lemma~\ref{lem:field-invariance} and Theorem~\ref{thm:log-gap} sharpens the upper bound $\PR_F(M) \le 2^d\,\CR(M)$ of~\cite[Lemma~5.6]{MZ26} by a super-logarithmic term for every degree $d \ge 2$.

\begin{theorem}\label{thm:multilinear-ub}
Let $F$ be any field, let $d \ge 1$, and let $M(x_1, \dots, x_d)$ be an $\cM_d$-matrix over $F$ with commutative rank $r := \CR(M)$.
\begin{enumerate}[label=(\arabic*)]
  \item If $r = 1$, then $\PR_F(M) = 1$.
  \item For every $r \ge 1$, define
  \[
    \delta_M(r) := 2r - \max_{\substack{x, y \ge 0 \\ x + y \le r}} \Bigl(\min\bigl(r,\, M(x)\bigr) + \min\bigl(r,\, M(y)\bigr)\Bigr).
  \]
  Suppose $r \ge 2$, and suppose either that $F$ is infinite or that $F$ is finite with $\MRk_F(M) = \CR(M) = r$. Then
  \[
    \PR_F(M) \le 4r - \delta_M(r) \quad (d = 2), \qquad \PR_F(M) \le 2^d r - d\,\delta_M(r) \quad (d \ge 3).
  \]
  Moreover, $\delta_M(r) \ge \max(2, s_2(r))$ for every $r \ge 2$, $\delta_M(8) \ge 4$, $\delta_M(2^k) \ge 6$ for every $k \ge 4$, $\delta_M(r) \ge 2\lfloor (\log_2 r)/3 \rfloor + 1$ for every $r \ge 4$, and for every integer $K \ge 1$ and every $r \ge 4 R_K$ (with $R_K, c_K$ as in Theorem~\ref{thm:log-gap}(3)),
  \[
    \delta_M(r) \ge c_K \prod_{j=1}^{K} \log_2^{(j)} r.
  \]
  In particular, $\PR_F(M) \le 2^d r - \Omega_K\bigl(d \prod_{j=1}^K \log^{(j)} r\bigr)$ for every $d \ge 2$ and every fixed $K \ge 1$.
\end{enumerate}
\end{theorem}

Finally, we investigate how the worst-case ratio $\ncrk(L)/\crk(L)$ depends on the dimension $m = \dim_F(L)$ of the matrix space. For each field $F$ and integer $m \ge 1$, put
\[
  \alpha_F(m) := \sup_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) > 0}} \frac{\ncrk(L)}{\crk(L)}.
\]

\begin{theorem}\label{thm:dim-bounds}
Let $F$ be any field.
\begin{enumerate}[label=(\arabic*)]
  \item If $\dim_F(L) \le 2$, then $\ncrk(L) = \crk(L)$, so $\alpha_F(1) = \alpha_F(2) = 1$.
  \item If $\dim_F(L) \le 3$ and $\crk(L) = r \ge 0$, then $\ncrk(L) \le \lfloor \frac{3}{2} r \rfloor$, and this bound is exact over every field $F$ and for every integer $r \ge 0$. In particular, $\alpha_F(3) = \frac{3}{2}$.
  \item \emph{($3$-dimensional column-span inequality.)} For any linear subspace $Q \subseteq \Mat_{c \times b}(\overline{F})$ with $\dim_{\overline{F}}(Q) \le 3$ and commutative rank $r_Q := \crk(Q)$, let $d_Q := \dim_{\overline{F}} \mathrm{span}\{\im(X) : X \in Q\}$ be its column-space dimension. Then
  \[
    d_Q \le 3\bigl(2 r_Q - \ncrk(Q)\bigr),
  \]
  and symmetrically the row-space dimension satisfies $d_Q^{\mathrm{row}} \le 3(2 r_Q - \ncrk(Q))$. This bound is sharp in every characteristic.
  \item Over every field $F$, we have $\alpha_F(4) \le \frac{5}{3}$, and for every integer $m \ge 4$,
  \[
    2 - \frac{1}{\lceil m/2 \rceil} \le \alpha_F(m) \le 2 - \frac{1}{3 \cdot 2^{m - 4}}.
  \]
  Moreover, if $\dim_F(L) \le 4$ and $\crk(L) = 6$, then $\ncrk(L) \le 9$ (exact in every characteristic); thus attaining $\ncrk(L) = 10$ at $r = 6$ (as in $X(2, 5)$) requires $\dim_F(L) \ge 5$.
\end{enumerate}
\end{theorem}

\emph{Proof overview.} Four algebraic ideas run through the paper. First, in Theorem~\ref{thm:tight-2d}, distinct modes of a Kronecker blow-up commute, so every partition-rank-$1$ term factors through a rank-$K$ intermediate space. For $B_p$, an explicit bijection pairs rows with columns, and the off-diagonal nonzeros form a directed graph in which the gap coordinate at the largest visited index strictly increases along any cycle. This shows that $B_p$ is permutation-equivalent over $\Z$ to a unitriangular matrix. Second, when a matrix space of rank $r$ is written in block form $B = \bigl(\begin{smallmatrix} P & Q \\ R & S \end{smallmatrix}\bigr)$ relative to a rank-$r$ element $A = \diag(I_r, 0)$, the telescoping adjugate expansion of $(t I_r + P)^{-1}$ over $\Z$ yields $S \equiv 0$ and the characteristic-free identities $R P^k Q \equiv 0$ ($k \ge 0$). These identities govern the small-rank obstructions ($M(5) = 7$, $M(8) = 13$, $M(12) \le 21$) and, combined with Kronecker canonical form for $2$-dimensional pencils, the $3$-dimensional column-span bound. Third, we analyze minimal compressions across two nested block decompositions. Compressing the outer lower-left block outside the row support of its residual subblock gives a lower bound on the number of covering columns in the inner block; a block-triangular rearrangement of that inner block gives a rank bound, and the argument balances the two. Iterating this step lifts $\Delta(r)$ from $\Omega(\log r)$ to the super-logarithmic bounds of Theorem~\ref{thm:log-gap}(3). Fourth, given a minimal compression over a finite extension of $F$, averaging $\dim_F U_j - \dim_F L(U_j)$ across the graded quotients of an $F$-filtration produces an $F$-defined compression of the same size without requiring separability or perfectness; this transfers every upper bound on $\ncrk$ over $\overline{F}$ directly to $\SR_F$ and $\PR_F$.

\emph{Organization.} Section~\ref{sec:invariance} establishes field invariance of minimal compression size (Lemma~\ref{lem:field-invariance}) and proves Theorem~\ref{thm:tight-2d}. Section~\ref{sec:exact-small} derives the identities $R P^k Q \equiv 0$ and proves the small-rank bounds of Theorem~\ref{thm:log-gap}(1). Section~\ref{sec:log-gap} proves the two-level minimal-compression lemmas (Lemmas~\ref{lem:defect-D} and~\ref{lem:bootstrap}) and completes Theorems~\ref{thm:log-gap} and~\ref{thm:multilinear-ub}. Section~\ref{sec:dim-bounds} proves Theorem~\ref{thm:dim-bounds} and closes with open questions. All proofs are purely algebraic and do not rely on computation; an ancillary Python script accompanying the archival package independently checks concrete small instances of the constructions, permutations, recursions, and inequalities.

\section{Field Invariance and Tightness of the Constant \texorpdfstring{$2^d$}{2\^{}d}}\label{sec:invariance}

We first show by a direct filtration argument that minimal compression size does not drop under algebraic field extensions (cf.~\cite[Corollary~3]{FR04}), without passing through free skew fields.

\begin{lemma}\label{lem:field-invariance}
Let $F$ be any field, and let $L \subseteq \Mat_{c \times b}(F)$ be an $F$-linear subspace of matrices. Then
\[
  \PR_F(L) = \ncrk_F(L) = \ncrk_{\overline{F}}(L).
\]
\end{lemma}

\begin{proof}
The equality $\PR_F(L) = \ncrk_F(L)$ is~\cite[Fact~6.1]{MZ26} (see also~\cite[Theorem~1]{FR04}), and $\ncrk_{\overline{F}}(L) \le \ncrk_F(L)$ is immediate from base extension. For the reverse inequality, choose a subspace $U^* \subseteq \overline{F}^b$ attaining $\ncrk_{\overline{F}}(L) = b - u + w$, where $u := \dim_{\overline{F}} U^*$ and $w := \dim_{\overline{F}} L_{\overline{F}}(U^*)$. Pick a basis of $U^*$ and let $K \subseteq \overline{F}$ be the subfield generated over $F$ by the finitely many coordinates of its basis vectors. Since $\overline{F}/F$ is algebraic, $e := [K : F] < \infty$. Set $U := \mathrm{span}_K(\text{basis}) \subseteq K^b$ and $W := L_K(U) \subseteq K^c$. Because $U \otimes_K \overline{F} = U^*$ and $W \otimes_K \overline{F} = L_{\overline{F}}(U^*)$, we have $\dim_K U = u$ and $\dim_K W = w$.

Fix an $F$-basis $(v_1, \dots, v_e)$ of $K$, identifying $K^b \cong \bigoplus_{j=1}^e F^b$ and $K^c \cong \bigoplus_{j=1}^e F^c$ so that every $A \in L \subseteq \Mat_{c \times b}(F)$ acts diagonally by $(z_1, \dots, z_e) \mapsto (A z_1, \dots, A z_e)$. Define the $F$-filtrations $P_j := \bigoplus_{i=1}^j F^b \subseteq K^b$ and $Q_j := \bigoplus_{i=1}^j F^c \subseteq K^c$ for $0 \le j \le e$, and form the graded quotients
\[
  U_j := (U \cap P_j)/(U \cap P_{j-1}) \hookrightarrow P_j/P_{j-1} \cong F^b, \qquad Y_j := (W \cap Q_j)/(W \cap Q_{j-1}) \hookrightarrow Q_j/Q_{j-1} \cong F^c.
\]
Then $\sum_{j=1}^e \dim_F U_j = \dim_F U = e u$ and $\sum_{j=1}^e \dim_F Y_j = \dim_F W = e w$. For every $A \in L$ and every $z \in U \cap P_j$, we have $A z \in W \cap Q_j$, and likewise $A(U \cap P_{j-1}) \subseteq W \cap Q_{j-1}$; hence $L(U_j) \subseteq Y_j$ and $\dim_F L(U_j) \le \dim_F Y_j$. Summing over $j = 1, \dots, e$ yields
\[
  \sum_{j=1}^e \bigl(\dim_F U_j - \dim_F L(U_j)\bigr) \ge \sum_{j=1}^e \bigl(\dim_F U_j - \dim_F Y_j\bigr) = e(u - w).
\]
By averaging, some $j \in \{1, \dots, e\}$ satisfies $\dim_F U_j - \dim_F L(U_j) \ge u - w$. Pairing $U_j \subseteq F^b$ with $(L(U_j))^\perp \subseteq (F^c)^\vee$ gives an $F$-defined compression of $L$ of size $b - \dim_F U_j + \dim_F L(U_j) \le b - u + w = \ncrk_{\overline{F}}(L)$.
\end{proof}

We now prove Theorem~\ref{thm:tight-2d} in the order~(1),~(3),~(2).

\begin{proof}[Proof of Theorem~\ref{thm:tight-2d}]
(1) Put $\mathcal{A} := \Mat_{k_1 \times k_1}(F) \otimes_F \dots \otimes_F \Mat_{k_d \times k_d}(F) \cong \Mat_{K \times K}(F)$ with $K = \prod_{i=1}^d k_i$. For each $i \in [d]$ and $j \in [n_i]$, set
\[
  \widehat{x}_{i, j} := I_{k_1} \otimes \dots \otimes I_{k_{i-1}} \otimes T_{i, j} \otimes I_{k_{i+1}} \otimes \dots \otimes I_{k_d} \in \mathcal{A}.
\]
Matrices $\widehat{x}_{i, j}$ and $\widehat{x}_{i', j'}$ belonging to distinct modes $i \neq i'$ commute in $\mathcal{A}$. For each subset $S \subseteq [d]$, define the $F$-linear map $\Phi_S : \cM_S \to \mathcal{A}$ on monomials by $\Phi_S(\prod_{i \in S} x_{i, j_i}) := \prod_{i \in S} \widehat{x}_{i, j_i}$, with $\Phi_\emptyset(1) := I_K$; the product does not depend on the ordering of $S$ by pairwise commutativity across distinct modes, and $\Phi_{[d]} = \Phi$. For any $S \subseteq [d]$, $\bar{S} := [d] \setminus S$, $f \in \cM_S$, and $g \in \cM_{\bar{S}}$, expanding both factors into monomials and using commutativity between modes in $S$ and $\bar{S}$ shows that
\[
  \Phi(f \cdot g) = \Phi_S(f) \cdot \Phi_{\bar{S}}(g) \in \Mat_{K \times K}(F).
\]

Now let $P = u \cdot v^T$ be any partition-rank-$1$ $\cM_d$-matrix, with $u = (u_1, \dots, u_a)^T \in \cM_S^a$ and $v = (v_1, \dots, v_b)^T \in \cM_{\bar{S}}^b$. The $(\alpha, \beta)$-th $K \times K$ block of $\Phi(P)$ is $\Phi(u_\alpha v_\beta) = \Phi_S(u_\alpha)\,\Phi_{\bar{S}}(v_\beta)$. Letting $\widetilde{U} \in \Mat_{a K \times K}(F)$ be the block column matrix with $\alpha$-th block $\Phi_S(u_\alpha)$ and $\widetilde{V} \in \Mat_{K \times b K}(F)$ be the block row matrix with $\beta$-th block $\Phi_{\bar{S}}(v_\beta)$, we obtain $\Phi(P) = \widetilde{U}\,\widetilde{V}$, whence $\rank_F(\Phi(P)) \le K$. Writing $M = \sum_{\ell=1}^R P_\ell$ with $R = \PR_F(M)$ and each $P_\ell$ of partition rank $1$, subadditivity of matrix rank gives $\rank_F(\Phi(M)) \le \sum_{\ell=1}^R \rank_F(\Phi(P_\ell)) \le R K$. Dividing by $K$ proves part~(1).

(3) Fix $p \ge 1$ and set $m := 2p + 1$, $k := p + 1$. Index the standard basis of $\Lambda^{p+1}(\Z^m) \otimes \Z^k$ (rows of $B_p$) by $\cR := \binom{[m]}{p+1} \times [k]$, writing each subset in increasing order as $T = (t_1 < \dots < t_{p+1})$. Index the standard basis of $\Lambda^p(\Z^m) \otimes \Z^k$ (columns of $B_p$) by $\cC := \binom{[m]}{p} \times [k]$, writing $S = (s_1 < \dots < s_p)$. Note that $|\cR| = |\cC| = N_p$. By definition of $B_p = \sum_{r=-p}^p L_{e_{p+1+r}} \otimes S_r$, row $(T, j)$ has a nonzero entry (equal to $\pm 1$) in column $(S, c)$ if and only if there exists $u \in [p+1]$ such that $S = T \setminus \{t_u\}$ and $c = j + p + 1 - t_u \in [k]$ (corresponding to $r = t_u - (p+1) = j - c \in [-p, p]$).

Define $\Psi : \cR \to \cC$ by
\[
  \Psi(T, j) := \bigl(T \setminus \{t_j\},\;\; j + p + 1 - t_j\bigr).
\]
For every $(T, j) \in \cR$, the strict inequalities $1 \le t_1 < \dots < t_{p+1} \le 2p + 1$ imply $j \le t_j \le j + p$, so $c = j + p + 1 - t_j \in [k]$ and $\Psi$ maps $\cR$ into $\cC$. To verify surjectivity (hence bijectivity, as $|\cR| = |\cC|$), take any $(S, c) \in \cC$, set $D := p + 1 - c \in \{0, \dots, p\}$, and put $a_0 := 0$, $a_i := s_i - i$ for $1 \le i \le p$, and $a_{p+1} := p + 1$. Because $0 = a_0 \le a_1 \le \dots \le a_p \le p + 1 = a_{p+1}$, the integer intervals $[a_{j-1}, a_j) \cap \Z$ ($1 \le j \le p + 1$) partition $\{0, \dots, p\}$; hence there is a unique $j \in [p+1]$ with $a_{j-1} \le D < a_j$. Setting $v := j + D$ satisfies $s_{j-1} = (j-1) + a_{j-1} \le j - 1 + D < v$ (when $j \ge 2$), $v = j + D < j + a_j = s_j$ (when $j \le p$), and $1 \le v \le 2p + 1$. Thus $T := S \cup \{v\} \in \binom{[m]}{p+1}$ has $j$-th smallest element $t_j = v$ and satisfies $\Psi(T, j) = (S, c)$.

Permute the columns of $B_p$ by $\Psi$, so that row $(T, j)$ and column $(T', j')$ refer to the entry of $B_p$ at row $(T, j)$ and column $\Psi(T', j')$. For $u = j$, every diagonal entry $((T, j), \Psi(T, j))$ equals $(-1)^{j-1} \in \{\pm 1\}$. Let $\cG_p$ be the directed graph on $\cR$ having an edge $(T, j) \to (T', j')$ whenever $(T', j') \neq (T, j)$ and the entry at row $(T, j)$, column $\Psi(T', j')$ is nonzero. For each $(T, j) \in \cR$, define its gap vector $d(T) = (d_1, \dots, d_{p+1}) \in \{0, \dots, p\}^{p+1}$ by $d_i := t_i - i$, so $0 \le d_1 \le \dots \le d_{p+1} \le p$. Every edge $(T, j) \to (T', j')$ arises from an index $u \in [p+1] \setminus \{j\}$ with $D := t_u - j = d_u + u - j \in \{0, \dots, p\}$ and $(T', j') = \Psi^{-1}(T \setminus \{t_u\},\, p + 1 - D)$. The sequence $a_i := s_i - i$ for $S = T \setminus \{t_u\}$ is given by $a_i = d_i$ for $1 \le i \le u - 1$ and $a_i = d_{i+1} + 1$ for $u \le i \le p$. There are two cases:
\begin{itemize}[leftmargin=2em]
  \item \emph{Right step ($u > j$).} Here $D = d_u + (u - j) \ge d_u + 1 > d_i = a_i$ for all $1 \le i \le u - 1$, so $j' \ge u > j$. Comparing $d'_i := t'_i - i$ with $d_i$ shows that $d'_i = d_i$ for $i < u$ and $i > j'$, while $d'_i = d_{i+1} + 1 \ge d_i + 1$ for $u \le i < j'$, and $d'_{j'} = D \ge d_{j'} + 1$ (since $D = d_u + u - j \ge d_u + 1$ if $j' = u$, and $D \ge a_{j'-1} = d_{j'} + 1$ if $j' > u$).
  \item \emph{Left step ($u < j$).} Here $D = d_u - (j - u) \le d_u - 1 < d_{i+1} + 1 = a_i$ for all $u \le i \le p$, so $j' \le u < j$. Comparing $d'_i$ with $d_i$ shows that $d'_i = d_i$ for $i < j'$ and $i > u$, while $d'_i = d_{i-1} - 1 \le d_i - 1$ for $j' < i \le u$, and $d'_{j'} = D \le d_{j'} - 1$ (since $D = d_u - (j - u) \le d_u - 1$ if $j' = u$, and $D < a_{j'} = d_{j'}$ if $j' < u$).
\end{itemize}
Suppose for contradiction that $\cG_p$ contains a directed cycle $(T^{(0)}, j^{(0)}) \to \dots \to (T^{(L)}, j^{(L)}) = (T^{(0)}, j^{(0)})$ of length $L \ge 1$, and put $M := \max_{0 \le \ell < L} j^{(\ell)} \in [p+1]$. Because $j^{(\ell+1)} \neq j^{(\ell)}$ at every step, at least one step enters $M$ via a right step ($j^{(\ell_0+1)} = M > j^{(\ell_0)}$). At every right step with $j^{(\ell+1)} = M$, the coordinate $d_M$ strictly increases; at every right step with $j^{(\ell+1)} < M$ and every left step (where $u^{(\ell)} < j^{(\ell)} \le M$), $d_M$ is unchanged. Therefore $d_M^{(0)} = d_M^{(L)} > d_M^{(0)}$, a contradiction.

Thus $\cG_p$ is acyclic. Ordering $\cR$ by any topological sort of $\cG_p$ (so that every edge $(T, j) \to (T', j')$ places $(T, j)$ before $(T', j')$) permutes $B_p$ into an upper-triangular integer matrix whose diagonal entries are $\pm 1$. Hence $\det_{\Z}(B_p) = \pm 1$; this proves part~(3).

(2) For any field $F$ and any nonzero $v \in F^{2p+1}$, extending $v$ to a basis of $F^{2p+1}$ gives $\ker(v \wedge \cdot) = v \wedge \Lambda^{p-1} F^{2p+1}$ of dimension $\binom{2p}{p-1}$, so $\rank_F X(p, 2p+1)(v) = \binom{2p+1}{p} - \binom{2p}{p-1} = \binom{2p}{p}$ identically for every $v \in F^{2p+1} \setminus \{0\}$ (and over $F(x_1, \dots, x_d)$). Evaluations of $M_{p, d}$ with some $v_i = 0$ give the zero matrix (rank $0$), whereas evaluations with all $v_i \neq 0$ have $\rank_F M_{p, d}(v_1, \dots, v_d) = \binom{2p}{p}^d$ by multiplicativity of matrix rank under Kronecker products; the same holds over $F(x_1, \dots, x_d)$. Thus $\MRk_F(M_{p, d}) = \CR(M_{p, d}) = \binom{2p}{p}^d$.

Trivially $\PR_F(M_{p, d}) \le \binom{2p+1}{p}^d$ (taking the rows of $M_{p, d}$). Conversely, apply part~(1) with $k_1 = \dots = k_d = p + 1$ and $T_{i, u} := S_{u - p - 1} \in \Mat_{(p+1) \times (p+1)}(F)$ for $1 \le u \le 2p + 1$. Under the canonical simultaneous row and column permutation interleaving the outer and inner tensor factors, $((\alpha_1, \dots, \alpha_d), (j_1, \dots, j_d)) \leftrightarrow ((\alpha_1, j_1), \dots, (\alpha_d, j_d))$, the matrix $\Phi(M_{p, d})$ is permutation-similar to $B_p^{\otimes d} \in \Mat_{N_p^d \times N_p^d}(F)$. By part~(3), $B_p$ is invertible over $F$, so $\rank_F(\Phi(M_{p, d})) = \rank_F(B_p^{\otimes d}) = N_p^d = (p+1)^d \binom{2p+1}{p}^d$. Part~(1) then implies $\PR_F(M_{p, d}) \ge \binom{2p+1}{p}^d$, so equality holds. Since $\binom{2p+1}{p}/\binom{2p}{p} = (2p+1)/(p+1) \to 2$, the ratio tends to $2^d$ over every field $F$; combining this with $\PR_F(M) \le 2^d\,\CR(M)$ for infinite fields~\cite[Lemma~5.6]{MZ26} completes part~(2).
\end{proof}

\section{Higher-Order Identities and Exact Bounds for Small Ranks}\label{sec:exact-small}

We next derive the block identities $R(B) P(B)^k Q(B) \equiv 0$ (in the notation of Lemma~\ref{lem:higher-id} below) and apply them to establish Theorem~\ref{thm:log-gap}(1).

\begin{lemma}\label{lem:higher-id}
Let $L \subseteq \Mat_{c \times b}(\overline{F})$ be a linear subspace of matrices with $r := \crk(L) \ge 1$ and $b, c > r$. Choose $A \in L$ with $\rank(A) = r$, pick bases of $\overline{F}^c$ and $\overline{F}^b$ with $A = \bigl(\begin{smallmatrix} I_r & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$, and write every $B \in L$ in block form $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & S(B) \end{smallmatrix}\bigr)$ with $P(B) \in \Mat_{r \times r}(\overline{F})$. Set $r_Q := \crk(Q(L))$ and $r_R := \crk(R(L))$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $S(B) \equiv 0$, and $R(B)\, P(B)^k\, Q(B) \equiv 0$ for every integer $k \ge 0$ and every $B \in L$;
  \item $r_Q + r_R \le r$ and $\ncrk(L) \le r + \min\bigl(\ncrk(Q(L)),\; \ncrk(R(L))\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $B \in L$, $1 \le i \le c - r$, and $1 \le j \le b - r$; let $r_i$ be row $i$ of $R(B)$ and $q_j$ be column $j$ of $Q(B)$. Since $\crk(L) = r$, the $(r + 1) \times (r + 1)$ minor of $t A + B$ on rows $\{1, \dots, r, r + i\}$ and columns $\{1, \dots, r, r + j\}$ vanishes identically in $\overline{F}[t]$:
\[
  0 \equiv \det \begin{pmatrix} t I_r + P(B) & q_j \\ r_i & s_{i, j}(B) \end{pmatrix}.
\]
The $t^r$-coefficient is $s_{i, j}(B)$, so $S(B) \equiv 0$. Setting $s_{i, j}(B) = 0$ and expanding over $\Z[\text{entries}, t]$ along the last column and then along the last row gives $-r_i\,\adj(t I_r + P(B))\,q_j \equiv 0$. Write $\chi_P(t) := \det(t I_r + P) = \sum_{m=0}^r e_m(P)\, t^{r - m}$ with $e_0(P) = 1$. Over the polynomial ring $\Z[\text{entries}][t]$, the matrix
\[
  Y(t) := \sum_{m=0}^{r-1} t^{r - 1 - m} \sum_{u=0}^{m} (-1)^u e_{m-u}(P)\, P^u
\]
satisfies the telescoping identity $(t I_r + P)\, Y(t) = \chi_P(t)\, I_r - \chi_P(-P) = \chi_P(t)\, I_r$ by the Cayley--Hamilton theorem. Multiplying $(t I_r + P)\,\adj(t I_r + P) = (t I_r + P)\, Y(t)$ on the left by $\adj(t I_r + P)$ and canceling the monic polynomial $\chi_P(t)$ in $\Z[\text{entries}][t]$ yields $\adj(t I_r + P) = Y(t)$. Extracting the $t^{r-1-m}$-coefficient of $-r_i Y(t) q_j \equiv 0$ gives $\sum_{u=0}^m (-1)^u e_{m-u}(P)\,(r_i P^u q_j) = 0$ for every $0 \le m \le r - 1$. Induction on $m$ shows that $r_i P^m q_j = 0$ for all $0 \le m \le r - 1$, and Cayley--Hamilton extends this to every $k \ge 0$. As $i, j$ were arbitrary, $R(B) P(B)^k Q(B) \equiv 0$ for all $k \ge 0$.

(2) At $k = 0$, $R(B) Q(B) \equiv 0$. Choosing $B_0$ in the nonempty Zariski-open intersection $\{B : \rank Q(B) = r_Q\} \cap \{B : \rank R(B) = r_R\}$ shows that $\im Q(B_0) \subseteq \ker R(B_0) \subseteq \overline{F}^r$, so $r_Q + r_R \le r$. Given a minimal $(p_1, q_1)$-compression of $Q(L)$, applying the corresponding basis changes to rows $1, \dots, r$ of $B$ and to columns $r + 1, \dots, b$ leaves $P(B)$ and $R(B)$ inside columns $1, \dots, r$ and preserves $S(B) = 0$; this produces a $(p_1, r + q_1)$-compression of $L$. Symmetrically for $R(L)$, we obtain $\ncrk(L) \le r + \min(\ncrk(Q(L)),\, \ncrk(R(L)))$.
\end{proof}

We also need the linear syzygy space of $\Alt_3$ in arbitrary characteristic.

\begin{lemma}\label{lem:alt3-syz}
Let $\overline{k}$ be an algebraically closed field, let $L$ be a finite-dimensional $\overline{k}$-vector space, let $u, s, t \in L^\vee$ be linearly independent, and put
\[
  A(B) := \Alt_3\bigl(u(B), s(B), t(B)\bigr) := \begin{pmatrix} 0 & u(B) & t(B) \\ -u(B) & 0 & -s(B) \\ -t(B) & s(B) & 0 \end{pmatrix}.
\]
Every row vector $r \in (L^\vee)^3$ of linear forms satisfying $r(B)\, A(B) \equiv 0$ is a $\overline{k}$-scalar multiple of $(s, t, -u)$. Symmetrically, every column vector $q \in (L^\vee)^3$ satisfying $A(B)\, q(B) \equiv 0$ is a $\overline{k}$-scalar multiple of $(s, t, -u)^T$.
\end{lemma}

\begin{proof}
Set $K_0 := \{C \in L : u(C) = s(C) = t(C) = 0\}$ and $A(B) := \Alt_3(u(B), s(B), t(B))$. For any $C \in K_0$ and $B \in L$, expanding $r(B + \lambda C)\,A(B + \lambda C) \equiv 0$ gives $r(C)\,A(B) = 0$ for all $B \in L$. Because the columns of $A(B)$ span $\overline{k}^3$ as $B$ varies, $r(C) = 0$ on $K_0$, so $r_1, r_2, r_3$ are linear forms in the independent variables $u, s, t$. The three entries of $r A = 0$ read $-u r_2 - t r_3 = 0$, $u r_1 + s r_3 = 0$, and $t r_1 - s r_2 = 0$ in the UFD $\overline{k}[u, s, t]$. From $u r_2 = -t r_3$ and $\deg r_i \le 1$, we get $r_2 = \gamma t$ and $r_3 = -\gamma u$ for some $\gamma \in \overline{k}$, and then $t r_1 = s r_2 = \gamma s t$ yields $r_1 = \gamma s$ (which also satisfies $u r_1 + s r_3 = 0$). Transposing $A^T = -A$ proves the column version.
\end{proof}

We also use the characteristic-free classification of matrix spaces of rank at most $2$~\cite{AL80,EH88,dSP15} as formulated in~\cite[Lemma~4.1 and Theorem~1.4]{Tom26b}. Every linear subspace $\cL \subseteq \Mat_{c \times b}(\overline{F})$ with $\crk(\cL) \le 2$ is of Type $(2, 0)$ ($\dim \im \cL \le 2$), Type $(0, 2)$ ($\dim \row \cL \le 2$), Type $(1, 1)$ ($\ncrk(\cL) \le 2$), or Type~4 (contained in $\Alt_3(\overline{F})$ inside a $3 \times 3$ block). Because every at most $2$-dimensional subspace of $\Alt_3(\overline{F})$ has $\ncrk \le 2$, the pair $(\crk(\cL), \ncrk(\cL)) = (2, 3)$ occurs if and only if $\cL$ is $\GL_c(\overline{F}) \times \GL_b(\overline{F})$-equivalent to the full $3$-dimensional space $\Alt_3(\overline{F})$ in a $3 \times 3$ block. In particular, the exact values $M(0) = 0$, $M(1) = 1$, $M(2) = 3$, $M(3) = 4$, $M(4) = 6$, and $M(6) = 10$ hold in every characteristic, with $M(6) = 10$ witnessed by $X(2, 5)$ via Theorem~\ref{thm:tight-2d}(3).

\begin{proposition}\label{prop:m5}
Every linear matrix space $L \subseteq \Mat_{c \times b}(F)$ with $\crk(L) = 5$ satisfies $\ncrk(L) \le 7$.
\end{proposition}

\begin{proof}
Pass to $L_{\overline{F}}$ via Lemma~\ref{lem:field-invariance} and suppose for contradiction that $\ncrk(L_{\overline{F}}) \ge 8$ (so $b, c \ge 8 > 5$). Write $A = \diag(I_5, 0)$ and $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$ as in Lemma~\ref{lem:higher-id}. From $\ncrk(L_{\overline{F}}) \le 5 + \min(\ncrk(Q), \ncrk(R))$, we obtain $\ncrk(Q) \ge 3$ and $\ncrk(R) \ge 3$. Since $M(1) = 1 < 3$, we have $r_Q \ge 2$ and $r_R \ge 2$; combined with $r_Q + r_R \le 5$, this leaves three cases for $(r_Q, r_R)$.

\emph{Case 1: $(r_Q, r_R) = (2, 2)$.} Here $\ncrk(Q) = \ncrk(R) = 3$, so both $Q(L_{\overline{F}})$ and $R(L_{\overline{F}})$ are full $3$-dimensional $\Alt_3(\overline{F})$ spaces, with $3$-dimensional column space $V_Q \subseteq \overline{F}^5$ and $3$-dimensional row space $W_R \subseteq (\overline{F}^5)^\vee$ (so $\dim W_R^\perp = 2$). Put $d := \dim(V_Q \cap W_R^\perp) \in \{0, 1, 2\}$.
\begin{itemize}[leftmargin=2em]
  \item If $d = 0$, then $\overline{F}^5 = V_Q \oplus W_R^\perp$. For generic $B$, the restriction $R(B)|_{V_Q}$ has rank $2$ and a $1$-dimensional kernel, contradicting that the $2$-plane $\im Q(B) \subseteq V_Q$ lies inside $\ker(R(B)|_{V_Q})$.
  \item If $d = 1$, then the quotient image $V_2 := (V_Q + W_R^\perp)/W_R^\perp$ is a $2$-dimensional subspace of $\overline{F}^5 / W_R^\perp \cong \overline{F}^3$. Because $R$ induces full $\Alt_3$ on $\overline{F}^5 / W_R^\perp$, the $1$-dimensional kernel of the induced map $\overline{R}(B)$ sweeps out all of $\mathbb{P}(\overline{F}^5 / W_R^\perp)$, so for generic $B$ we have $\ker \overline{R}(B) \not\subseteq V_2$. Hence $\rank(R(B)|_{V_Q}) = 2$ and $\dim \ker(R(B)|_{V_Q}) = 1$, contradicting $\im Q(B) \subseteq \ker(R(B)|_{V_Q})$ (as $\dim \im Q(B) = 2$).
  \item If $d = 2$, choose a basis $(e_1, \dots, e_5)$ of $\overline{F}^5$ with $W_R^\perp = \langle e_1, e_2 \rangle$, $V_Q = \langle e_1, e_2, e_3 \rangle$, and $W_R = \langle e_3^*, e_4^*, e_5^* \rangle$. Then $R(B) Q(B)$ equals the outer product of column $3$ of $R(B)$ and row $3$ of $Q(B)$. Since $\overline{F}[L_{\overline{F}}]$ is an integral domain, one of these two vectors vanishes identically, contradicting that both spaces are full $\Alt_3$.
\end{itemize}

\emph{Case 2: $(r_Q, r_R) = (2, 3)$.} Here $Q(L_{\overline{F}})$ is full $3$-dimensional $\Alt_3(\overline{F})$. Applying simultaneous inverse basis changes on rows and columns $\{1, \dots, 5\}$ (acting by $U$ on rows and $U^{-1}$ on columns, which preserves $A$) and column operations on $\{6, \dots, b\}$, we put the top $3$ rows of $Q(B)$ into $\Alt_3(u(B), s(B), t(B))$ in columns $6, 7, 8$, with rows $4, 5$ and remaining columns of $Q(B)$ identically zero, where $u, s, t \in L_{\overline{F}}^\vee$ are linearly independent. Split $R(B) = [R_1(B) \mid R_2(B)]$ into $3$ and $2$ columns. Then $R Q \equiv 0$ gives $R_1 \Alt_3(u, s, t) \equiv 0$, so by Lemma~\ref{lem:alt3-syz} every row of $R_1$ is a scalar multiple of $(s, t, -u)$. Row operations on rows $6, \dots, c$ bring $R(B)$ to
\[
  R(B) = \begin{pmatrix} \alpha s(B) & \alpha t(B) & -\alpha u(B) & \mathbf{r}_{12}(B) \\ 0 & 0 & 0 & R_{22}(B) \end{pmatrix}, \qquad \alpha \in \{0, 1\}.
\]
If $\crk(R_{22}) \le 1$, then $R_{22}$ has a compression of size at most $1$; adjoining row $1$ of $R$ yields $\ncrk(R) \le 2 < 3$, a contradiction. Thus $\crk(R_{22}) = 2$. Write $P(B) = \bigl(\begin{smallmatrix} P_{11} & P_{12} \\ P_{21} & P_{22} \end{smallmatrix}\bigr)$ with $P_{11}$ of size $3 \times 3$ and $P_{21}$ of size $2 \times 3$. By Lemma~\ref{lem:higher-id}(1) at $k = 1$, $R(B) P(B) Q(B) \equiv 0$; extracting the bottom $c - 6$ rows and columns $6, 7, 8$ gives $R_{22}(B)\, P_{21}(B)\, \Alt_3(u, s, t) \equiv 0$. Because $R_{22}(B)$ has $2$ columns and generic rank $2$, it is generically injective, so $P_{21}(B)\, \Alt_3(u, s, t) \equiv 0$ identically. By Lemma~\ref{lem:alt3-syz}, both rows of $P_{21}(B)$ are scalar multiples of $(s, t, -u)$. Consequently, in rows $\{4, 5, 6\}$ of the full matrix $B$, columns $\{1, 2, 3\}$ equal $(c_4, c_5, \alpha)^T (s, t, -u)$ and columns $\{6, \dots, b\}$ vanish identically. A row operation supported on rows $\{4, 5, 6\}$ eliminates columns $\{1, 2, 3\}$ from two of those three rows without affecting rows $\{1, 2, 3\}$, rows $\{7, \dots, c\}$, or columns $\{6, \dots, b\}$. Then rows $\{1, 2, 3\}$, the remaining row among $\{4, 5, 6\}$, and columns $\{4, 5\}$ cover every nonzero entry of $B$ (including $A = \diag(I_5, 0)$). This produces a $(4, 2)$-compression of size $6 < 8$, a contradiction.

\emph{Case 3: $(r_Q, r_R) = (3, 2)$.} Apply Case~2 to the transposed space $L_{\overline{F}}^T$.
\end{proof}

Before proving $M(8) \le 13$, we isolate the $8 \times 6$ obstruction at rank $4$.

\begin{lemma}\label{lem:8x6}
Over any algebraically closed field $\overline{k}$, there is no linear subspace $Q \subseteq \Mat_{8 \times 6}(\overline{k})$ satisfying $\crk(Q) = 4$, $\ncrk(Q) = 6$, and $\dim\mathrm{span}\{\im(X) : X \in Q\} = 8$.
\end{lemma}

\begin{proof}
Suppose such a subspace $Q$ exists. Pick $A \in Q$ of rank $4$, put $A = \diag(I_4, 0)$, and write every $X \in Q$ as $X = \bigl(\begin{smallmatrix} P_Q(X) & Q_Q(X) \\ R_Q(X) & 0 \end{smallmatrix}\bigr)$, where $P_Q, R_Q$ have size $4 \times 4$ and $Q_Q$ has size $4 \times 2$. By Lemma~\ref{lem:higher-id}, $R_Q Q_Q \equiv 0$, $R_Q P_Q Q_Q \equiv 0$, and $6 = \ncrk(Q) \le 4 + \min(\ncrk(Q_Q), \ncrk(R_Q))$, so $\ncrk(Q_Q) \ge 2$ and $\ncrk(R_Q) \ge 2$. Since $Q_Q$ has $2$ columns and $M(1) = 1$, we obtain $\crk(Q_Q) = 2$ and hence $\crk(R_Q) = 2$.

Classify the $4 \times 4$ rank-$2$ space $R_Q(Q)$ via~\cite[Lemma~4.1]{Tom26b}:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Type $(2, 0)$ or Type~4 ($\Alt_3$).} Here $\dim \mathrm{span}\{\im R_Q(X)\} \le 3$, so all columns of $Q$ lie in a subspace of $\overline{k}^8$ of dimension at most $4 + 3 = 7 < 8$, a contradiction.
  \item \emph{Type $(0, 2)$.} After conjugation on rows and columns $\{1, \dots, 4\}$ (preserving $I_4$), $R_Q = [R_{Q,1} \mid 0]$ with $R_{Q,1}$ of size $4 \times 2$ and $\crk(R_{Q,1}) = 2$. Splitting $Q_Q = \bigl[\begin{smallmatrix} Q_{Q,1} \\ Q_{Q,2} \end{smallmatrix}\bigr]$ into $2 \times 2$ blocks, $R_{Q,1} Q_{Q,1} \equiv 0$ with $R_{Q,1}$ generically injective gives $Q_{Q,1} \equiv 0$, so $\crk(Q_{Q,2}) = 2$. Then $R_Q P_Q Q_Q = R_{Q,1} P_{12} Q_{Q,2} \equiv 0$ on the nonempty open set $\{\rank R_{Q,1} = 2\} \cap \{\rank Q_{Q,2} = 2\}$ implies $P_{12} \equiv 0$. Rows $\{3, 4\}$ and columns $\{1, 2\}$ then form a $(2, 2)$-compression of $Q$ of size $4 < 6$, a contradiction.
  \item \emph{Type $(1, 1)$.} After row operations on $\{5, 6, 7, 8\}$ and conjugation on rows and columns $\{1, 2, 3, 4\}$ (preserving $I_4$), we have
  \[
    R_Q(X) = \begin{pmatrix} r_{5,1}(X) & \mathbf{r}_5(X) \\ \mathbf{r}_{\mathrm{col}}(X) & 0_{3 \times 3} \end{pmatrix},
  \]
  where $\mathbf{r}_5$ is $1 \times 3$ and $\mathbf{r}_{\mathrm{col}}$ is $3 \times 1$, with $\mathbf{r}_{\mathrm{col}} \not\equiv 0$ (otherwise $R_Q$ is of Type $(2, 0)$). From $R_Q Q_Q \equiv 0$ on rows $\{6, 7, 8\}$, row $1$ of $Q_Q$ vanishes identically; let $Q_{Q,2}$ be rows $\{2, 3, 4\}$ of $Q_Q$ (size $3 \times 2$, $\crk(Q_{Q,2}) = 2$). From $R_Q Q_Q \equiv 0$ on row $5$ and $R_Q P_Q Q_Q \equiv 0$ on rows $\{6, 7, 8\}$, both $\mathbf{r}_5$ and $\mathbf{p}_1 := (p_{1,2}, p_{1,3}, p_{1,4})$ satisfy $\mathbf{r}_5 Q_{Q,2} \equiv 0$ and $\mathbf{p}_1 Q_{Q,2} \equiv 0$. Let $\mathbf{m} := (m_{23}, -m_{13}, m_{12}) \in \overline{k}[Q]_2^3 \setminus \{0\}$ be the signed $2 \times 2$ minors of $Q_{Q,2}$, put $h := \gcd(m_{23}, m_{13}, m_{12})$ in the UFD $\overline{k}[Q]$, and set $\mathbf{m}_0 := \mathbf{m}/h$, of homogeneous degree $d_0 := 2 - \deg h \in \{0, 1, 2\}$. Every polynomial row vector annihilating $Q_{Q,2}$ is a polynomial multiple of $\mathbf{m}_0$.
  \begin{itemize}[leftmargin=1.5em]
    \item If $d_0 = 2$, then $\mathbf{p}_1 \equiv 0$ and $\mathbf{r}_5 \equiv 0$; rows $\{2, 3, 4\}$ and column $1$ give $\ncrk(Q) \le 4 < 6$, a contradiction.
    \item If $d_0 = 1$, then $\mathbf{p}_1$ and $\mathbf{r}_5$ are $\overline{k}$-linearly dependent. A row operation on rows $\{1, 5\}$ eliminates columns $\{2, 3, 4\}$ from one of $\{1, 5\}$ without disturbing columns $\{5, 6\}$ (which vanish on rows $\{1, 5\}$). Then rows $\{2, 3, 4\}$, the remaining row of $\{1, 5\}$, and column $1$ yield a $(4, 1)$-compression of size $5 < 6$, a contradiction.
    \item If $d_0 = 0$, then $\mathbf{m}_0 \in \overline{k}^3 \setminus \{0\}$ is constant. Conjugation on rows and columns $\{2, 3, 4\}$ (preserving $I_4$ and column $1$) sets $\mathbf{m}_0 = (1, 0, 0)$, so row $2$ of $Q_Q$ (the first row of $Q_{Q,2}$) vanishes identically and the bottom $2 \times 2$ block of $Q_{Q,2}$ has generic rank $2$. Then $\mathbf{r}_5 Q_{Q,2} \equiv 0$ and $\mathbf{p}_1 Q_{Q,2} \equiv 0$ imply $r_{5,3} = r_{5,4} = p_{1,3} = p_{1,4} \equiv 0$, and rows $\{2, 3, 4\}$ together with columns $\{1, 2\}$ form a $(3, 2)$-compression of size $5 < 6$, a contradiction. \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\begin{proposition}\label{prop:m8-m12}
Every linear matrix space $L \subseteq \Mat_{c \times b}(F)$ satisfies $\ncrk(L) \le 13$ when $\crk(L) = 8$, and $\ncrk(L) \le 21$ when $\crk(L) = 12$.
\end{proposition}

\begin{proof}
We pass to $L_{\overline{F}}$ via Lemma~\ref{lem:field-invariance}.

\emph{Case $r = 8$.} Suppose for contradiction that $\crk(L_{\overline{F}}) = 8$ and $\ncrk(L_{\overline{F}}) \ge 14$. Put $A = \diag(I_8, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$. By Lemma~\ref{lem:higher-id}(2), $\ncrk(Q) \ge 6$ and $\ncrk(R) \ge 6$. Since $M(3) = 4 < 6$ and $r_Q + r_R \le 8$, we obtain $r_Q = r_R = 4$ and $\ncrk(Q) = \ncrk(R) = 6$. Put $V_Q := \mathrm{span}\{\im Q(B)\} \subseteq \overline{F}^8$ ($d_Q := \dim V_Q$) and $W_R := \mathrm{span}\{\row R(B)\} \subseteq (\overline{F}^8)^\vee$ ($d_R := \dim W_R$).

First, $d_Q = d_R = 8$. Put $E := W_R^\perp \subseteq \overline{F}^8$, of dimension $e := 8 - d_R \le 2$ (as $d_R \ge \ncrk(R) = 6$). On the nonempty Zariski-open subset $\cU := \{\rank Q = 4\} \cap \{\rank R = 4\}$, $R Q = 0$ and $\dim \im Q = 4 = \dim \ker R$ imply $\im Q(B) = \ker R(B) \supseteq E$, so the projection $\overline{Q}$ modulo $E$ has rank $4 - e$ on $\cU$. Because $\{\rank \overline{Q} = \crk(\overline{Q})\}$ is nonempty Zariski-open and intersects $\cU$, we have $\crk(\overline{Q}) = 4 - e$. Lifting a minimal compression of $\overline{Q}$ adds $e$ rows, so $6 = \ncrk(Q) \le e + M(4 - e)$. Both $e = 2$ ($2 + M(2) = 5$) and $e = 1$ ($1 + M(3) = 5$) fail, so $d_R = 8$ and symmetrically $d_Q = 8$.

Second, every minimal $(p, q)$-compression of $R$ ($p + q = 6$) equals $(6, 0)$. Write $R = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ R_{21} & 0 \end{smallmatrix}\bigr)$ ($p$ rows in $R_1$, $q$ columns in $R_{21}$) and $Q = \bigl(\begin{smallmatrix} Q_1 \\ Q_2 \end{smallmatrix}\bigr)$ ($q$ and $8 - q$ rows). Minimality implies $\ncrk(R_{21}) = q$, and $R_{21} Q_1 \equiv 0$ implies $\crk(Q_1) \le q - \crk(R_{21})$. Inspecting $p \in \{0, \dots, 5\}$ rules out every value:
\begin{itemize}[leftmargin=2em]
  \item $p = 0, q = 6$: $R$ is supported in $6$ columns, contradicting $d_R = 8$.
  \item $p = 1, q = 5$: $\ncrk(R_{21}) = 5 > M(3)$ implies $\crk(R_{21}) \ge 4$, so $\crk(Q_1) \le 1$ and $\ncrk(Q) \le 3 + M(1) = 4 < 6$.
  \item $p = 2, q = 4$: $\ncrk(R_{21}) = 4 > M(2)$ implies $\crk(R_{21}) \ge 3$, so $\crk(Q_1) \le 1$ and $\ncrk(Q) \le 4 + M(1) = 5 < 6$.
  \item $p = 3, q = 3$: $\ncrk(R_{21}) = 3 > M(1)$ implies $\crk(R_{21}) \in \{2, 3\}$. If $\crk(R_{21}) = 3$, then $Q_1 \equiv 0$ and $\ncrk(Q) \le 5 < 6$. If $\crk(R_{21}) = 2$, then $R_{21}$ is full $\Alt_3(u, s, t)$ on columns $\{1, 2, 3\}$, so by Lemma~\ref{lem:alt3-syz} every column of $Q_1$ is a scalar multiple of $(s, t, -u)^T$. After column operations on $Q$, at most one column (say column $1$) of $Q_1$ is nonzero, while the remaining columns vanish on rows $\{1, 2, 3\}$ and form a submatrix $Q'_2$ in rows $\{4, \dots, 8\}$. If $Q_1 \equiv 0$, then $\ncrk(Q) \le 5 < 6$; otherwise, on the nonempty open set $\{Q_1 \neq 0\} \cap \{\rank Q'_2 = \crk(Q'_2)\}$, column $1$ is independent of the remaining columns, so $4 = r_Q \ge 1 + \crk(Q'_2)$. Hence $\crk(Q'_2) \le 3$ and $\ncrk(Q) \le 1 + M(3) = 5 < 6$.
  \item $p = 4, q = 2$ and $p = 5, q = 1$: $\ncrk(R_{21}) = q$ implies $\crk(R_{21}) = q$, so $Q_1 \equiv 0$ and $d_Q \le 8 - q < 8$.
\end{itemize}
Symmetrically, every minimal compression of $Q$ is $(0, 6)$. Deleting zero columns after a column basis change produces $Q_0 \subseteq \Mat_{8 \times 6}(\overline{F})$ with $\crk(Q_0) = 4$, $\ncrk(Q_0) = 6$, and column space $\overline{F}^8$, contradicting Lemma~\ref{lem:8x6}. Thus $M(8) \le 13$.

\emph{Case $r = 12$.} By~\cite[Theorem~1.4(2)]{Tom26b} (or the recursion in Theorem~\ref{thm:log-gap}(1) below), $\ncrk(L_{\overline{F}}) \le 22$. Suppose for contradiction that $\crk(L_{\overline{F}}) = 12$ and $\ncrk(L_{\overline{F}}) = 22$. Write $A = \diag(I_{12}, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$. From $22 \le 12 + \min(\ncrk(Q), \ncrk(R))$ and $M(5) = 7 < 10$ (Proposition~\ref{prop:m5}), we obtain $r_Q = r_R = 6$ and $\ncrk(Q) = \ncrk(R) = 10$. Putting $e := 12 - d_R \le 2$, the projection argument above gives $10 \le e + M(6 - e)$, which fails for $e = 1$ ($1 + M(5) = 8$) and $e = 2$ ($2 + M(4) = 8$); hence $d_R = d_Q = 12$.

Now block-decompose $Q(L_{\overline{F}}) \subseteq \Mat_{12 \times (b - 12)}(\overline{F})$ around a rank-$6$ matrix $A' = \diag(I_6, 0)$ as $X = \bigl(\begin{smallmatrix} P'(X) & Q'(X) \\ R'(X) & 0 \end{smallmatrix}\bigr)$, where $R'$ has size $6 \times 6$. From $10 \le 6 + \min(\ncrk(Q'), \ncrk(R'))$ and $M(2) = 3 < 4$, we get $r_{Q'} = r_{R'} = 3$ and $\ncrk(Q') = \ncrk(R') = 4$. Putting $d_{Q'} := \dim \mathrm{span}\{\im Q'\} \le 6$ and $d_{R'} := \dim \mathrm{span}\{\row R'\} \le 6$, we claim $d_{Q'} = d_{R'} = 6$: setting $e' := 6 - d_{R'} \le 2$, the projection $\overline{Q'}$ modulo $(W_{R'})^\perp$ satisfies $4 \le e' + \ncrk(\overline{Q'})$ with $\crk(\overline{Q'}) = 3 - e'$. This fails at $e' = 2$ ($2 + M(1) = 3$); at $e' = 1$, it forces $\crk(\overline{Q'}) = 2$ and $\ncrk(\overline{Q'}) = 3$, so $\overline{Q'}$ is full $\Alt_3$ inside a $3$-plane of $\overline{F}^6 / (W_{R'})^\perp$, whence $d_{Q'} \le 1 + 3 = 4$, and applying the symmetric $e' = 2$ bound to $R'$ gives $\ncrk(R') \le 2 + M(1) = 3 < 4$, a contradiction. Thus $d_{Q'} = d_{R'} = 6$.

Let $(p', q')$ be any minimal compression of $R'$ ($p' + q' = 4$). The case $(0, 4)$ contradicts $d_{R'} = 6$, while $(3, 1)$ and $(2, 2)$ force $\crk(R'_{21}) = q'$, $Q'_1 \equiv 0$, and $d_{Q'} \le 6 - q' < 6$. Hence $(p', q') \in \{(4, 0), (1, 3)\}$. If $(p', q') = (4, 0)$, then $\dim \mathrm{span}\{\im R'\} \le 4$. If $(p', q') = (1, 3)$, then $\ncrk(R'_{21}) = 3$. We cannot have $\crk(R'_{21}) = 3$, since otherwise $Q'_1 \equiv 0$ and $d_{Q'} \le 3 < 6$; hence $\crk(R'_{21}) = 2$ and $\ncrk(R'_{21}) = 3$, so $R'_{21}$ is $\Alt_3$ in a $3 \times 3$ block with $2$ zero rows. Thus $\dim \mathrm{span}\{\im R'_{21}\} = 3$ and $\dim \mathrm{span}\{\im R'\} \le 1 + 3 = 4$. In both cases, $d_Q \le 6 + \dim \mathrm{span}\{\im R'\} \le 10 < 12$, contradicting $d_Q = 12$. Thus $M(12) \le 21$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log-gap}(1)]
Exactness at $r = 0, \dots, 8$ follows from Propositions~\ref{prop:m5} and~\ref{prop:m8-m12},~\cite[Theorem~1.4(2)]{Tom26b}, and the direct sums in independent variables $0$, $E_{11}$, $\Alt_3$, $\Alt_3 \oplus E_{11}$, $\Alt_3^{\oplus 2}$, $\Alt_3^{\oplus 2} \oplus E_{11}$, $X(2, 5)$ (via Theorem~\ref{thm:tight-2d}(3)), $X(2, 5) \oplus E_{11}$, and $X(2, 5) \oplus \Alt_3$ (using additivity of $\crk$ and $\ncrk$ under direct sums in independent variables).

For the closed form of $H_{12}$, put $f(r) := 2r - s_2(r)$ and
\[
  H_{\mathrm{cl}}(r) := f(r) - I(r; 4, 6) - I(r; 8, 9) - I(r; 12, 13) \qquad (r \ge 1),
\]
with $H_{\mathrm{cl}}(0) := 0$. Direct evaluation of the recursion matches $H_{\mathrm{cl}}$ on $0 \le r \le 12$, as summarized in Table~\ref{tab:small-r}. For every $r \ge 13$, shifting $r$ right by one bit preserves leading binary prefixes outside the $t = 0$ intervals $[4, 6), [8, 9), [12, 13)$, so $H_{\mathrm{cl}}(r) - H_{\mathrm{cl}}(\lfloor r/2 \rfloor) = f(r) - f(\lfloor r/2 \rfloor) = r$; thus $H_{12}(r) = H_{\mathrm{cl}}(r)$ for all $r \ge 0$. For $13 \le r \le 25$, the recursion $H_{12}(r) = r + H_{12}(\lfloor r/2 \rfloor)$ yields the strictly increasing sequence
\[
  \bigl(H_{12}(13), \dots, H_{12}(25)\bigr) = (23, 25, 26, 29, 30, 33, 34, 37, 38, 40, 41, 45, 46),
\]
which together with Table~\ref{tab:small-r} confirms $H_{12}(r) > H_{12}(r - 1)$ for $1 \le r \le 25$; strict monotonicity then follows for all $r \ge 26$ by induction. Induction via Lemma~\ref{lem:higher-id}(2) and Propositions~\ref{prop:m5}--\ref{prop:m8-m12} proves $M(r) \le H_{12}(r)$ for all $r \ge 0$.

\begin{table}[htb]
\centering
\small
\caption{Exact values and recursive upper bounds $H_{12}(r)$ on $M(r)$ for $0 \le r \le 12$, defects $\Delta(r) = 2r - M(r)$, and extremal witnesses. Added: later work gives $M(9) = 14$ and $M(10) = 16$~\cite[Theorem~1.2]{Tom26d}, and $M(11) = 17$ and $M(12) = 20$~\cite[Theorems~1.1 and~1.2]{Tom26f}.}\label{tab:small-r}
\smallskip
\begin{tabular}{@{}rcccc@{}}
\toprule
$r$ & $H_{12}(r)$ & $M(r)$ & $\Delta(r)$ & Lower-bound witness \\
\midrule
$0$  & $0$  & $0$  & ---     & $\{0\}$ \\
$1$  & $1$  & $1$  & $1$     & $E_{11}$ \\
$2$  & $3$  & $3$  & $1$     & $\Alt_3$ \\
$3$  & $4$  & $4$  & $2$     & $\Alt_3 \oplus E_{11}$ \\
$4$  & $6$  & $6$  & $2$     & $\Alt_3^{\oplus 2}$ \\
$5$  & $7$  & $7$  & $3$     & $\Alt_3^{\oplus 2} \oplus E_{11}$ \\
$6$  & $10$ & $10$ & $2$     & $X(2, 5)$ \\
$7$  & $11$ & $11$ & $3$     & $X(2, 5) \oplus E_{11}$ \\
$8$  & $13$ & $13$ & $3$     & $X(2, 5) \oplus \Alt_3$ \\
$9$  & $15$ & $\in [14, 15]$ & $\in [3, 4]$ & $X(2, 5) \oplus \Alt_3 \oplus E_{11}$ \\
$10$ & $17$ & $\in [16, 17]$ & $\in [3, 4]$ & $X(2, 5) \oplus \Alt_3^{\oplus 2}$ \\
$11$ & $18$ & $\in [17, 18]$ & $\in [4, 5]$ & $X(2, 5) \oplus \Alt_3^{\oplus 2} \oplus E_{11}$ \\
$12$ & $21$ & $\in [20, 21]$ & $\in [3, 4]$ & $X(2, 5)^{\oplus 2}$ \\
\bottomrule
\end{tabular}
\end{table}

Finally, let $r \ge 7$. If $s_2(r) \ge 3$, then $2r - H_{12}(r) \ge 3$. If $s_2(r) = 1$, then $r = 2^k \ge 8$, so $I(r; 4, 6) = I(r; 8, 9) = 1$ and $2r - H_{12}(r) = 3$. If $s_2(r) = 2$, write $r = 2^k + 2^j$ with $k > j \ge 0$ and $k \ge 3$: when $j = k - 1$, $r = 12 \cdot 2^{k-3}$ has $I(r; 12, 13) = 1$; when $j \le k - 2$, $4 \cdot 2^{k-2} \le r \le 5 \cdot 2^{k-2}$ has $I(r; 4, 6) = 1$. In every case $\Delta(r) \ge 2r - H_{12}(r) \ge 3$. Exactness of the threshold $r = 7$ is witnessed by $X(2, 5)$ at $r = 6$ ($\Delta(6) = 2$).
\end{proof}

\section{Super-Logarithmic Gaps and Multilinear Partition Rank}\label{sec:log-gap}

We now prove the two compression lemmas (Lemmas~\ref{lem:defect-D} and~\ref{lem:bootstrap}) and use them to complete the proofs of Theorems~\ref{thm:log-gap} and~\ref{thm:multilinear-ub}.

\begin{lemma}\label{lem:defect-D}
Assume $D \ge 1$ and $r_0 \ge 1$ are integers such that $\Delta(t) \ge D$ for every integer $t \ge r_0$. Let $r > D$ be an integer and let $L \subseteq \Mat_{c \times b}(\overline{F})$ be a linear subspace with $\crk(L) = r$ and $\ncrk(L) = 2r - D$. Fix $A \in L$ of rank $r$ with $A = \diag(I_r, 0)$, write $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$ for $B \in L$, and set $V_Q := \mathrm{span}\{\im Q(B) : B \in L\} \subseteq \overline{F}^r$, $W_R := \mathrm{span}\{\row R(B) : B \in L\} \subseteq (\overline{F}^r)^\vee$, $d_Q := \dim V_Q$, and $d_R := \dim W_R$.
\begin{enumerate}[label=(\arabic*)]
  \item If $r \ge \max(D + 1,\; 2 r_0 + D - 1)$, then $r$ is even, $r_Q = r_R = r/2$, and $\ncrk(Q) = \ncrk(R) = r - D$.
  \item If $r \ge \max(D + 1,\; 2 r_0 + 2 D)$, then in addition $d_Q = d_R = r$.
  \item If $r \ge \max(D + 1,\; 2 r_0 + 2 D,\; 4 r_0 + D - 2)$, then every minimal $(p, q)$-compression of $R(L)$ equals $(r - D,\, 0)$. Consequently, $\dim \mathrm{span}\{\im R(B) : B \in L\} \le r - D$, and hence
  \[
    \dim \mathrm{span}\{\im B : B \in L\} \le r + (r - D) = 2r - D.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $b, c \ge \ncrk(L) = 2r - D > r$, the blocks $Q(L)$ and $R(L)$ are non-empty. By Lemma~\ref{lem:higher-id}(2), $r_Q + r_R \le r$ and $2r - D = \ncrk(L) \le r + \min(\ncrk(Q), \ncrk(R))$, so $\ncrk(Q) \ge r - D > 0$ and $\ncrk(R) \ge r - D > 0$; in particular $r_Q, r_R \ge 1$. By Theorem~\ref{thm:log-gap}(1) ($\Delta(t) \ge 1$ for all $t \ge 1$, cf.~\cite[Proposition~1.11]{DM18}), $2 r_Q - 1 \ge \ncrk(Q) \ge r - D$, whence $r_Q \ge (r - D + 1)/2 \ge r_0$, and symmetrically $r_R \ge r_0$. The hypothesis $\Delta(t) \ge D$ for $t \ge r_0$ then gives $\ncrk(Q) \le 2 r_Q - D$ and $\ncrk(R) \le 2 r_R - D$. Adding yields
\[
  2r - 2D \le \ncrk(Q) + \ncrk(R) \le 2(r_Q + r_R) - 2D \le 2r - 2D.
\]
Equality holds throughout: $r_Q + r_R = r$, $\ncrk(Q) = 2 r_Q - D = r - D$, and $\ncrk(R) = 2 r_R - D = r - D$, so $r_Q = r_R = r/2$ and $r$ is even.

(2) Since $2 r_0 + 2 D > 2 r_0 + D - 1$, part~(1) holds. Set $E := W_R^\perp \subseteq \overline{F}^r$ and $e := \dim E = r - d_R \ge 0$. Because $R$ admits a $(0, d_R)$-compression, $d_R \ge \ncrk(R) = r - D$, so $0 \le e \le D$. On the nonempty Zariski-open subset $\cU := \{B \in L : \rank Q(B) = r/2,\; \rank R(B) = r/2\}$, $R(B) Q(B) = 0$ and $\dim \im Q(B) = r/2 = \dim \ker R(B)$ imply $\im Q(B) = \ker R(B) \supseteq E$. Let $\overline{Q}(L) \subseteq \Hom(\overline{F}^{b-r}, \overline{F}^r / E)$ be the projection of $Q$ modulo $E$. Every $B \in \cU$ satisfies $\rank \overline{Q}(B) = r/2 - e$; since $\{B \in L : \rank \overline{Q}(B) = \crk(\overline{Q})\}$ is nonempty Zariski-open and intersects $\cU$, we have $\crk(\overline{Q}) = r/2 - e$. Lifting a minimal compression of $\overline{Q}$ back to $\overline{F}^r$ adds $e$ rows, so
\[
  r - D = \ncrk(Q) \le e + \ncrk(\overline{Q}) \le e + M(r/2 - e).
\]
Because $e \le D$ and $r \ge 2 r_0 + 2 D$, we have $r/2 - e \ge r_0$, so $M(r/2 - e) \le 2(r/2 - e) - D = r - 2e - D$. Thus $r - D \le r - e - D$, so $e = 0$ and $d_R = r$. Applying the same argument to $L^T$ shows that $d_Q = r$.

(3) Let $(p, q)$ be any minimal compression of $R(L)$, so $p + q = r - D$. If $q = r - D$ ($p = 0$), then $R$ is supported in $r - D < r$ columns, contradicting $d_R = r$. Suppose for contradiction that $1 \le q \le r - D - 1$. Since $c \ge 2r - D$ and $p + q = r - D$, we have $c - r - p \ge q \ge 1$. Applying row operations on $\overline{F}^{c-r}$ and conjugation on rows and columns $\{1, \dots, r\}$ of $B$ (preserving $A = \diag(I_r, 0)$), write
\[
  R(B) = \begin{pmatrix} R_{11}(B) & R_{12}(B) \\ R_{21}(B) & 0 \end{pmatrix}, \qquad Q(B) = \begin{pmatrix} Q_1(B) \\ Q_2(B) \end{pmatrix},
\]
where $R_{11}, R_{12}$ have $p$ rows, $R_{21}$ has $c - r - p \ge 1$ rows and $q$ columns, and $Q_1$ has $q$ rows. Because $R_{21}$ has $q$ columns, we have $\ncrk(R_{21}) \le q$; strict inequality would yield a compression of $R$ of size $p + \ncrk(R_{21}) < p + q$, contradicting minimality. Hence $\ncrk(R_{21}) = q$. We also have $Q_1 \not\equiv 0$, since otherwise $d_Q \le r - q < r$, contradicting part~(2).

Let $(p_1, q_1)$ be a minimal compression of $Q_1$, so $p_1 + q_1 = \ncrk(Q_1) \le q$. Because $q_1 \le \ncrk(Q_1) \le q \le r - D - 1 < r - D \le b - r$, we have $b - r - q_1 \ge 1$. Apply a basis change on columns $\{r + 1, \dots, b\}$ together with conjugation on rows and columns $\{1, \dots, q\}$ of $B$. This updates columns $\{1, \dots, q\}$ of $R$ (in particular $R_{21}$) and rows and columns $\{1, \dots, q\}$ of $P$, while preserving $A = \diag(I_r, 0)$ and the bottom-right zero block of $R$. In these coordinates,
\[
  Q_1(B) = \begin{pmatrix} Q_{11}(B) & Q_{12}(B) \\ Q_{21}(B) & 0 \end{pmatrix}, \qquad R_{21}(B) = \begin{pmatrix} R_{21}^{(1)}(B) & R_{21}^{(2)}(B) \end{pmatrix},
\]
where $Q_{11}, Q_{12}$ have $p_1$ rows, $Q_{11}, Q_{21}$ have $q_1$ columns, $Q_{12}$ has $b - r - q_1 \ge 1$ columns, and $R_{21}^{(1)}$ has $p_1$ columns. When $p_1 = q$, minimality forces $q_1 = 0$, $R_{21}^{(2)}$ has no columns, $Q_{12} = Q_1$, and $R_{21}^{(1)} = R_{21}$.

Suppose $p_1 \ge 1$. On the remaining $b - r - q_1$ columns, the identity $R_{21} Q_1 \equiv 0$ reduces to $R_{21}^{(1)} Q_{12} \equiv 0$ in $\overline{F}^{p_1}$, so $\crk(R_{21}^{(1)}) + \crk(Q_{12}) \le p_1$. On the other hand, minimality of $(p_1, q_1)$ for $Q_1$ implies $\ncrk(Q_{12}) = p_1$, since otherwise $q_1 + \ncrk(Q_{12}) < p_1 + q_1$. Likewise, $\ncrk(R_{21}) = q$ implies $\ncrk(R_{21}^{(1)}) = p_1$, since otherwise $(q - p_1) + \ncrk(R_{21}^{(1)}) < q$. Because $p_1 \ge 1$, both $Q_{12}$ and $R_{21}^{(1)}$ are nonzero, so Theorem~\ref{thm:log-gap}(1) ($\Delta \ge 1$) implies $2\crk(Q_{12}) \ge p_1 + 1$ and $2\crk(R_{21}^{(1)}) \ge p_1 + 1$. Adding shows that $\crk(Q_{12}) + \crk(R_{21}^{(1)}) \ge p_1 + 1 > p_1$, a contradiction.

Thus $p_1 = 0$, meaning $Q_1$ is supported in its first $q_1 = \ncrk(Q_1)$ columns, and $Q(B)$ has block lower-triangular form
\[
  Q(B) = \begin{pmatrix} Q_{21}(B) & 0 \\ Q_{31}(B) & Q_{32}(B) \end{pmatrix},
\]
where $Q_{21}$ has size $q \times q_1$ with $k_1 := \crk(Q_{21}) = \crk(Q_1) \ge 1$, and $Q_{32}$ has size $(r - q) \times (b - r - q_1)$ (with $b - r - q_1 \ge 1$) and $k_2 := \crk(Q_{32}) \ge 0$. For any block lower-triangular matrix $\bigl(\begin{smallmatrix} X & 0 \\ Y & Z \end{smallmatrix}\bigr)$, $\rank \ge \rank(X) + \rank(Z)$; evaluating on the nonempty Zariski-open set $\{\rank Q_{21} = k_1\} \cap \{\rank Q_{32} = k_2\}$ implies $k_1 + k_2 \le r_Q = r/2$. Covering $Q$ by its first $q_1$ columns together with a minimal compression of $Q_{32}$ yields
\[
  r - D = \ncrk(Q) \le q_1 + \ncrk(Q_{32}) = \ncrk(Q_1) + \ncrk(Q_{32}).
\]
If $k_2 = 0$, then $Q_{32} \equiv 0$, so $Q$ admits a $(0, q_1)$-compression and $r - D \le q_1 = \ncrk(Q_1) \le q$, contradicting $q \le r - D - 1$. Hence $k_2 \ge 1$, so $\Delta(k_1) \ge 1$ and $\Delta(k_2) \ge 1$; we obtain
\[
  r - D \le \bigl(2 k_1 - \Delta(k_1)\bigr) + \bigl(2 k_2 - \Delta(k_2)\bigr) \le r - \Delta(k_1) - \Delta(k_2),
\]
whence $\Delta(k_1) + \Delta(k_2) \le D$. Meanwhile, $r - D \le 2(k_1 + k_2) - 2$ implies $4\max(k_1, k_2) \ge 2(k_1 + k_2) \ge r - D + 2 \ge 4 r_0$, so $\max(k_1, k_2) \ge r_0$. By hypothesis $\Delta(\max(k_1, k_2)) \ge D$, while $\Delta(\min(k_1, k_2)) \ge 1$; hence $\Delta(k_1) + \Delta(k_2) \ge D + 1 > D$, a contradiction.

Thus $(r - D,\, 0)$ is the unique minimal compression of $R(L)$. In particular, $\dim \mathrm{span}\{\im R(B) : B \in L\} \le r - D$, and since every column of $B$ lies in $\overline{F}^r \oplus \mathrm{span}\{\im R(B)\}$, we obtain $\dim \mathrm{span}\{\im B : B \in L\} \le 2r - D$.
\end{proof}

To push $\Delta(r)$ beyond $\Omega(\log r)$, we generalize the two-level compression step to allow an arbitrary defect excess $\eta \ge 0$ below $D/3$.

\begin{lemma}\label{lem:bootstrap}
Let $D \ge 1$ and $r_0 \ge 1$ be integers such that $\Delta(t) \ge D$ for every integer $t \ge r_0$. Let $\eta \ge 0$ be an integer with $3\eta < D$ such that
\[
  \Delta(t) \ge 4\eta + 1 \qquad \text{for every integer } t \ge \left\lceil \frac{D - 3\eta + 1}{2} \right\rceil.
\]
Then $\Delta(r) \ge D + \eta + 1$ for every integer $r \ge 8 r_0 + 4 D + 9\eta$, and in particular for every integer $r \ge 16 r_0$.
\end{lemma}

\begin{proof}
First observe that $16 r_0 > 8 r_0 + 4 D + 9\eta$. Indeed, for any integer $t \ge 1$, the $t \times t$ scalar space $\{u I_t : u \in F\}$ satisfies $\crk = \ncrk = t$, so $M(t) \ge t$ and $\Delta(t) \le t$. At $t = r_0$, this yields $D \le \Delta(r_0) \le r_0$. Since $3\eta \le D - 1 \le r_0 - 1$, we obtain $8 r_0 + 4 D + 9\eta \le 15 r_0 - 3 < 16 r_0$.

Now let $r \ge 8 r_0 + 4 D + 9\eta$ and let $L \subseteq \Mat_{c \times b}(F)$ have $\crk(L) = r$. Pass to $L_{\overline{F}}$ via Lemma~\ref{lem:field-invariance}, and suppose for contradiction that $\ncrk(L_{\overline{F}}) \ge 2r - (D + \eta)$. Put $\delta := 2r - \ncrk(L_{\overline{F}})$. Since $r \ge 8 r_0 > r_0$, we have $\delta \ge \Delta(r) \ge D$, so $\delta = D + \eta_0$ for an integer $0 \le \eta_0 \le \eta$. Because $3\eta_0 \le 3\eta < D$, $\lceil (D - 3\eta_0 + 1)/2 \rceil \ge \lceil (D - 3\eta + 1)/2 \rceil$, $4\eta_0 + 1 \le 4\eta + 1$, and $r \ge 8 r_0 + 4 D + 9\eta_0$, replacing $\eta$ by $\eta_0$ preserves all hypotheses. We therefore assume $\ncrk(L_{\overline{F}}) = 2r - D - \eta$.

\emph{Step 1 (Level~$1$ decomposition).} Because $b, c \ge \ncrk(L_{\overline{F}}) = 2r - D - \eta > r$, pick $A \in L_{\overline{F}}$ of rank $r$ with $A = \diag(I_r, 0)$ and write $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$ via Lemma~\ref{lem:higher-id}. Then $R Q \equiv 0$, $r_Q + r_R \le r$, and $\ncrk(Q), \ncrk(R) \ge r - D - \eta > 0$, so $r_Q, r_R \ge 1$. Since $\Delta(t) \ge 1$ for $t \ge 1$, we have $2 r_Q - 1 \ge \ncrk(Q) \ge r - D - \eta$, whence $r_Q \ge (r - D - \eta + 1)/2 > r_0$ and symmetrically $r_R > r_0$. Hence $\delta_Q := 2 r_Q - \ncrk(Q) \ge D$ and $\delta_R := 2 r_R - \ncrk(R) \ge D$. Setting $s := r - r_Q - r_R \ge 0$ and summing $\ncrk(Q) + \ncrk(R) \ge 2r - 2D - 2\eta$ yields $\delta_Q + \delta_R + 2 s \le 2 D + 2\eta$. Thus $\delta_Q, \delta_R \in [D, D + 2\eta]$ and $s \le \eta$. Moreover, $2 r_Q = \ncrk(Q) + \delta_Q \ge r - \eta$ and similarly $2 r_R \ge r - \eta$, so
\[
  \frac{r - \eta}{2} \le r_Q \le \frac{r + \eta}{2}, \qquad \frac{r - \eta}{2} \le r_R \le \frac{r + \eta}{2}.
\]
(When $\eta = 0$ and $r$ is odd, this already yields a contradiction.)

\emph{Step 2 (Level~$2$ decomposition on $Q$).} Put $r' := r_Q$ and $\eta' := \delta_Q - D \in [0, 2\eta]$, so $\ncrk(Q) = 2 r' - D - \eta'$. Note that $r' \ge (r - \eta)/2 \ge 4 r_0 + 2 D + 4\eta > D + \eta'$, whence $b - r \ge \ncrk(Q) > r'$ and $r - r' \ge (r - \eta)/2 > 0$. Pick $A' \in Q(L_{\overline{F}})$ of rank $r'$. Apply a basis change $U$ on $\overline{F}^r$ (simultaneously sending $P \mapsto U P U^{-1}$ and $R \mapsto R U^{-1}$, which preserves $A = \diag(I_r, 0)$ and $R Q \equiv 0$) and a basis change $V$ on $\overline{F}^{b - r}$ so that $A' = \diag(I_{r'}, 0)$. Writing $X = \bigl(\begin{smallmatrix} P'(X) & Q'(X) \\ R'(X) & 0 \end{smallmatrix}\bigr)$ for $X \in Q(L_{\overline{F}})$, Step~1 applies directly to $Q(L_{\overline{F}})$ (as it uses only $r' > D + \eta'$ and $(r' - D - \eta' + 1)/2 \ge r_0$). This yields $r_{Q'}, r_{R'} \in [(r' - \eta')/2, (r' + \eta')/2]$, $\ncrk(Q'), \ncrk(R') \ge r' - D - \eta'$, $\delta_{Q'}, \delta_{R'} \in [D, D + 2\eta']$ (in particular $\delta_{R'} \le D + 4\eta$), and
\[
  \ncrk(R') = 2 r_{R'} - \delta_{R'} \le (r' + \eta') - D = r' - D + \eta'.
\]

\emph{Step 3 (Lower bound $q' \ge D - 3\eta$).} Let $(p', q')$ be a minimal compression of $R'$, so $r' - D - \eta' \le p' + q' = \ncrk(R') \le r' - D + \eta'$. Apply row operations on rows $\{r' + 1, \dots, r\}$ of $Q$ and conjugation on rows and columns $\{1, \dots, r'\}$ of $P'$, updating $R$ and $P$ accordingly so that $A$, $A'$, $R Q \equiv 0$, and $R' Q' \equiv 0$ are preserved. In these coordinates,
\[
  R'(X) = \begin{pmatrix} R'_{11}(X) & R'_{12}(X) \\ R'_{21}(X) & 0 \end{pmatrix}, \qquad Q'(X) = \begin{pmatrix} Q'_1(X) \\ Q'_2(X) \end{pmatrix},
\]
where $R'_{11}, R'_{12}$ have $p'$ rows, $R'_{21}$ has $q'$ columns and $m_{\mathrm{bot}} := r - r' - p'$ rows, and $Q'_1$ has $q'$ rows. From $2 r' \le r + \eta$ we have $r - r' \ge r' - \eta$, and since $p' \le r' - D + \eta'$,
\[
  m_{\mathrm{bot}} = r - r' - p' \ge (r' - \eta) - (r' - D + \eta') = D - \eta - \eta' \ge D - 3\eta \ge 1.
\]
Likewise, $r' - q' \ge D - \eta' \ge D - 2\eta \ge 1$.

Partition the $r$ rows of $Q$ (and columns of $R$) into the top $r' + p'$ coordinates $W_{\mathrm{top}}$ and the bottom $m_{\mathrm{bot}}$ coordinates $W_{\mathrm{bot}}$, and write $R = \begin{pmatrix} R_{\mathrm{top}} & R_{\mathrm{bot}} \end{pmatrix}$. Let $Q_{\mathrm{rest}}$ be the $r \times (b - r - q')$ matrix obtained from $Q$ by deleting its first $q'$ columns; note $b - r - q' > r' - q' \ge 1$. Deleting $q'$ columns lowers rank by at most $q'$, so $\crk(Q_{\mathrm{rest}}) \ge r' - q' \ge 1$. Since the bottom $m_{\mathrm{bot}}$ rows of $Q$ equal $\begin{pmatrix} R'_{21} & 0 & 0 \end{pmatrix}$, $Q_{\mathrm{rest}}$ vanishes identically on $W_{\mathrm{bot}}$, and $R Q_{\mathrm{rest}} \equiv 0$ reduces to $R_{\mathrm{top}}(B)\, Q_{\mathrm{rest},\,\mathrm{top}}(B) \equiv 0$ inside $\overline{F}^{r' + p'}$. Hence
\[
  \crk(R_{\mathrm{top}}) \le (r' + p') - \crk(Q_{\mathrm{rest}}) \le (r' + p') - (r' - q') = p' + q' = \ncrk(R').
\]
We next check that $\crk(R_{\mathrm{top}}) \ge r_0$. Covering $R$ by a minimal compression of $R_{\mathrm{top}}$ and all $m_{\mathrm{bot}} \le r - r' \le (r + \eta)/2$ columns of $R_{\mathrm{bot}}$ gives $r - D - \eta \le \ncrk(R_{\mathrm{top}}) + (r + \eta)/2$. If $\crk(R_{\mathrm{top}}) \le r_0 - 1$, then $\ncrk(R_{\mathrm{top}}) \le 2(r_0 - 1)$ and therefore $r \le 4 r_0 - 4 + 2 D + 3\eta < 8 r_0 + 4 D + 9\eta$, which is impossible. Therefore $\crk(R_{\mathrm{top}}) \ge r_0$ and $\Delta(\crk(R_{\mathrm{top}})) \ge D$, so $\ncrk(R_{\mathrm{top}}) \le 2(p' + q') - D$. Covering $R$ by a minimal compression of $R_{\mathrm{top}}$ together with the $m_{\mathrm{bot}} = r - r' - p'$ columns of $R_{\mathrm{bot}}$ yields
\[
  r - D - \eta \le \ncrk(R) \le (2 p' + 2 q' - D) + (r - r' - p') = r - r' + \ncrk(R') + q' - D \le r - 2 D + \eta' + q'.
\]
Rearranging gives $q' \ge D - \eta - \eta' \ge D - 3\eta \ge 1$.

\emph{Step 4 (Upper bound on $q'$ and contradiction from a block-triangular form of $R'$).} Minimality of $(p', q')$ for $R'$ implies $\ncrk(R'_{21}) = q'$, since otherwise $p' + \ncrk(R'_{21}) < p' + q'$. We first claim that $q' \le 2 r_0 + D + \eta' - 1$.

If $q' < 2 r_0$, this bound holds trivially. Assume $q' \ge 2 r_0$, and let $(p'_1, q'_1)$ be a minimal compression of $Q'_1$, which has size $q' \times (b - r - r')$ with $b - r - r' \ge r' - D - \eta' \ge 1$. Suppose for contradiction that $p'_1 \ge 1$. Then $q'_1 < b - r - r'$, since otherwise all $b - r - r'$ columns form a smaller $(0, q'_1)$-compression of $Q'_1$. Conjugating rows and columns $\{1, \dots, q'\}$ of $P'$ (which updates columns $\{1, \dots, q'\}$ of $R'_{21}$) and applying column operations on $Q'$, write
\[
  Q'_1 = \begin{pmatrix} Q'_{11} & Q'_{12} \\ Q'_{21} & 0 \end{pmatrix}, \qquad R'_{21} = \begin{pmatrix} R'_{21}{}^{(1)} & R'_{21}{}^{(2)} \end{pmatrix},
\]
where $Q'_{12}$ has $p'_1 \ge 1$ rows and $b - r - r' - q'_1 \ge 1$ columns, and $R'_{21}{}^{(1)}$ has $p'_1$ columns; when $p'_1 = q'$, we have $q'_1 = 0$, $Q'_{12} = Q'_1$, and $R'_{21}{}^{(1)} = R'_{21}$. Minimality yields $\ncrk(Q'_{12}) = p'_1$ and $\ncrk(R'_{21}{}^{(1)}) = p'_1$. Because $p'_1 \ge 1$, the base bound $\Delta \ge 1$ implies $2\crk(Q'_{12}) \ge p'_1 + 1$ and $2\crk(R'_{21}{}^{(1)}) \ge p'_1 + 1$, contradicting $R'_{21}{}^{(1)} Q'_{12} \equiv 0$ in $\overline{F}^{p'_1}$.

Thus $p'_1 = 0$, so $Q'_1$ is supported in its first $q'_1 = \ncrk(Q'_1)$ columns. Covering $Q'$ by those $q'_1$ columns and the $r' - q'$ rows of $Q'_2$ yields $r' - D - \eta' \le q'_1 + (r' - q')$, so $q' - q'_1 \le D + \eta'$. Put $k'_1 := \crk(Q'_1)$. If $k'_1 = 0$, then $q'_1 = 0$ and $q' \le D + \eta' < 2 r_0 + D + \eta' - 1$. If $k'_1 \ge 1$, then $\ncrk(R'_{21}) = q' \ge 2 r_0$ yields $\crk(R'_{21}) \ge r_0$ and $\Delta(\crk(R'_{21})) \ge D$. From $R'_{21} Q'_1 \equiv 0$ we have $\crk(R'_{21}) + k'_1 \le q'$, so adding $q' \le 2\crk(R'_{21}) - D$ and $q'_1 \le 2 k'_1 - \Delta(k'_1)$ gives $D + \Delta(k'_1) \le q' - q'_1 \le D + \eta'$. Hence $\Delta(k'_1) \le \eta' \le 2\eta < D$. Because $\Delta(t) \ge D$ for all $t \ge r_0$, we must have $k'_1 \le r_0 - 1$, whence $q'_1 \le 2 k'_1 - 1 \le 2 r_0 - 3$ and $q' \le 2 r_0 + D + \eta' - 3 < 2 r_0 + D + \eta' - 1$. This establishes the claimed upper bound on $q'$.

Now we derive the final contradiction on $R'$. By the upper bound on $q'$ and $r' \ge 4 r_0 + 2 D + 4\eta \ge 4 r_0 + 2 D + 2\eta'$,
\[
  p' = \ncrk(R') - q' \ge (r' - D - \eta') - (2 r_0 + D + \eta' - 1) = r' - 2 r_0 - 2 D - 2\eta' + 1 \ge 2 r_0 + 1 > 2 r_0 - 1.
\]
In particular $p' \ge 1$, so minimality of $(p', q')$ for $R'$ gives $\ncrk(R'_{12}) = p'$. The base bound $\Delta \ge 1$ yields $2\crk(R'_{12}) - 1 \ge p' \ge 2 r_0 - 1$, whence $\crk(R'_{12}) \ge r_0$ and $\Delta(\crk(R'_{12})) \ge D$. On the other hand, Step~3 gives $q' \ge D - 3\eta \ge 1$ and $\ncrk(R'_{21}) = q'$, so $2\crk(R'_{21}) - 1 \ge q' \ge D - 3\eta$, which yields $\crk(R'_{21}) \ge \lceil (D - 3\eta + 1)/2 \rceil$ and therefore $\Delta(\crk(R'_{21})) \ge 4\eta + 1$ by hypothesis.

Swapping the two column blocks of $R'$ yields the block upper-triangular matrix $\bigl(\begin{smallmatrix} R'_{12} & R'_{11} \\ 0 & R'_{21} \end{smallmatrix}\bigr)$, whose rank at every point is at least $\rank(R'_{12}) + \rank(R'_{21})$. Evaluating on the nonempty Zariski-open intersection $\{\rank R'_{12} = \crk(R'_{12})\} \cap \{\rank R'_{21} = \crk(R'_{21})\}$ over $\overline{F}$ shows that $\crk(R'_{12}) + \crk(R'_{21}) \le r_{R'}$. Combining these inequalities produces
\begin{align*}
  D + 4\eta + 1
  &\le \Delta\bigl(\crk(R'_{12})\bigr) + \Delta\bigl(\crk(R'_{21})\bigr) \\
  &\le 2\bigl(\crk(R'_{12}) + \crk(R'_{21})\bigr) - (p' + q')
  \le 2 r_{R'} - \ncrk(R') = \delta_{R'} \le D + 2\eta' \le D + 4\eta,
\end{align*}
a contradiction. Therefore $\Delta(r) \ge D + \eta + 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log-gap}(2)--(4)]
(2) Let $r \ge R_{\mathrm{next}}(D, r_0)$ and let $L \subseteq \Mat_{c \times b}(F)$ have $\crk(L) = r$. Pass to $L_{\overline{F}}$ via Lemma~\ref{lem:field-invariance} and suppose for contradiction that $\ncrk(L_{\overline{F}}) \ge 2r - D$; since $r \ge r_0$, $\ncrk(L_{\overline{F}}) = 2r - D$. Because $r > \max(D + 1, 2 r_0 + 2 D)$, Lemma~\ref{lem:defect-D}(1)--(2) applies to $L_{\overline{F}}$: $r$ is even, $r' := r/2$, and $Q(L_{\overline{F}}) \subseteq \Mat_{2 r' \times (b - r)}(\overline{F})$ satisfies $\crk(Q) = r'$, $\ncrk(Q) = 2 r' - D$, and $d_Q = 2 r'$. Because $r' \ge \max(D + 1,\, 2 r_0 + 2 D,\, 4 r_0 + D - 2)$ and $Q(L_{\overline{F}})$ has $2 r' > 2 r' - D > r'$ rows and $b - r \ge 2 r' - D > r'$ columns, Lemma~\ref{lem:defect-D}(3) applies directly to $Q(L_{\overline{F}})$ and yields $d_Q \le 2 r' - D = r - D < r = d_Q$, a contradiction. Thus $\Delta(r) \ge D + 1$.

Now define the threshold sequence $\tilde{r}_0(3) := 7$ and $\tilde{r}_0(D + 1) := R_{\mathrm{next}}(D, \tilde{r}_0(D))$ for $D \ge 3$. By part~(1) and the step above, $\Delta(r) \ge D$ for every $r \ge \tilde{r}_0(D)$ and every $D \ge 3$. Note that $\tilde{r}_0(3) = 7 \le 8^1$, and we prove jointly by induction on $D \ge 4$ that
\[
  D < \tilde{r}_0(D) \le 8^{D - 2} - D.
\]
For $D = 4$, $\tilde{r}_0(4) = 2\max(4, 20, 29) = 58$, so $4 < 58 \le 60 = 8^2 - 4$. Given $D < \tilde{r}_0(D) \le 8^{D - 2} - D$ for $D \ge 4$, we have $2\tilde{r}_0(D) \ge 2 D + 2 > D + 2$, whence $4\tilde{r}_0(D) + D - 2 > \max(D + 1,\; 2\tilde{r}_0(D) + 2 D)$ and $\tilde{r}_0(D + 1) = 8\tilde{r}_0(D) + 2 D - 4$. Then $\tilde{r}_0(D + 1) > 10 D - 4 > D + 1$ and
\[
  \tilde{r}_0(D + 1) \le 8(8^{D - 2} - D) + 2 D - 4 = 8^{D - 1} - 6 D - 4 \le 8^{D - 1} - (D + 1),
\]
completing the induction. In particular, $\tilde{r}_0(D) \le 8^{D - 2}$ for every $D \ge 3$. Given any $r \ge 7$: at $r = 7$, $\Delta(7) = 3 \ge \lfloor (\log_2 7)/3 \rfloor + 2 = 2$; for $r \ge 8$, put $D := \lfloor (\log_2 r)/3 \rfloor + 2 \ge 3$, so $r \ge 8^{D - 2} \ge \tilde{r}_0(D)$ and $\Delta(r) \ge D$. For $1 \le r \le 6$, $\lfloor (\log_2 r)/3 \rfloor = 0$ and $\Delta(r) \ge 1$. Combined with Lemma~\ref{lem:field-invariance}, this proves part~(2).

(3) Recall $R_1 := 2^{64}$, $R_{K+1} := 2^{32 R_K}$ ($K \ge 1$), and $c_K := \frac{1}{3} \cdot 48^{-(K - 1)}$. Two threshold bounds hold by induction on $K \ge 1$:
\begin{itemize}[leftmargin=2em]
  \item $32 R_K \le T_{K+4} - 6$ (hence $R_K < T_{K+4}$): at $K = 1$, $32 R_1 = 2^{69} \le 2^{65536} - 6 = T_5 - 6$; inductively, $R_{K+1} = 2^{32 R_K} \le \frac{1}{64} T_{K+5}$, so $32 R_{K+1} \le \frac{1}{2} T_{K+5} \le T_{K+5} - 6$.
  \item $\log_2^{(K+1)}(R_{K+1}) \ge 69$: at $K = 1$, $\log_2^{(2)}(R_2) = \log_2(2^{69}) = 69$; inductively, $\log_2^{(K+2)}(R_{K+2}) = \log_2^{(K+1)}(32 R_{K+1}) > \log_2^{(K+1)}(R_{K+1}) \ge 69$.
\end{itemize}
We prove $\Delta(r) \ge c_K \prod_{j=1}^K \log_2^{(j)} r$ for all $r \ge R_K$ by induction on $K \ge 1$. For $K = 1$ and $r \ge 2^{64} \ge 7$, part~(2) gives $\Delta(r) \ge \lfloor (\log_2 r)/3 \rfloor + 2 > \frac{1}{3} \log_2 r = c_1 \log_2^{(1)} r$.

Assume the bound holds for $K \ge 1$, and let $r \ge R_{K+1} = 2^{32 R_K}$. Set $s_0 := \lfloor \sqrt{r} \rfloor$, $N := \lfloor \frac{1}{8}\log_2 r \rfloor$, and $s_i := 16^i s_0$ for $0 \le i \le N$, so $s_N \le 2^{(\log_2 r)/2} \sqrt{r} = r$. Since $r \ge R_2 = 2^{2^{69}}$, we have $s_0 > \frac{1}{2}\sqrt{r} \ge 7$, $\log_2 s_0 > \frac{1}{2}\log_2 r - 1$, and $D_0 := \lfloor (\log_2 s_0)/3 \rfloor + 2 > (\log_2 r)/8 \ge 2^{66}$. By part~(2), $\Delta(t) \ge D_0$ for every integer $t \ge s_0$.

Set $t_* := \lceil D_0 / 4 \rceil$. Then $t_* \ge (\log_2 r)/32 \ge R_K$, so by the induction hypothesis every integer $t \ge t_*$ satisfies
\[
  \Delta(t) \ge c_K \prod_{j=1}^{K} \log_2^{(j)}\!\left(\frac{\log_2 r}{32}\right) =: P.
\]
Put $x_j := \log_2^{(j+1)}(r)$ ($1 \le j \le K$), $y_1 := \log_2((\log_2 r)/32) = x_1 - 5$, and $y_{j+1} := \log_2(y_j)$ ($1 \le j \le K - 1$). From $r \ge R_{K+1}$ we have $x_K \ge 69$; defining $a_0 := 69$ and $a_{m+1} := 2^{a_m}$ gives $x_{K - m} \ge a_m$ for $0 \le m \le K - 1$. In particular, $y_1 = x_1 - 5 \ge \frac{64}{69} x_1 > \frac{1}{2} x_1$, so $y_2 = \log_2(y_1) > x_2 - 1$. Because $\log_2(u - 1) \ge \log_2(u) - 1$ for every $u \ge 2$ and $x_j \ge 69$, induction gives $y_j \ge x_j - 1$ for every $2 \le j \le K$. Using $x_K \ge 69$, $x_{K-1} \ge 2^{69}$, and $x_{j-1} = 2^{x_j} \ge 2 x_j$ yields
\[
  \prod_{j=1}^{K} \frac{y_j}{x_j} \ge \frac{64}{69}\prod_{j=2}^{K}\left(1 - \frac{1}{x_j}\right) \ge \frac{64}{69}\left(1 - \frac{1}{69} - \frac{1}{2^{68}}\right) > 0.9.
\]
Furthermore, $P \ge 5$: at $K = 1$, $P = \frac{1}{3} y_1 \ge \frac{64}{3} > 5$. For $K \ge 2$, every $y_j \ge 68$ ($j \ge 2$) while $y_1 > \frac{1}{2} x_1 \ge \frac{1}{2} a_{K-1}$. Because $\frac{1}{2}\cdot 2^{69} > 720 = 15 \cdot 48$ and $2^u \ge 48 u$ for all $u \ge 10$, induction gives $\frac{1}{2} a_{K-1} \ge 15 \cdot 48^{K-1}$, whence $P \ge c_K y_1 \ge 5$.

Set $\eta := \lfloor P / 5 \rfloor \ge 1$. Then $4\eta + 1 \le \frac{4}{5} P + 1 \le P \le \Delta(t)$ for all $t \ge t_*$. Also $P \le \Delta(t_*) \le t_* < D_0/4 + 1$ gives $3\eta < \frac{3}{20} D_0 + \frac{3}{5} < \frac{1}{2} D_0$. Hence for every integer $D \ge D_0$, we have $3\eta < D/2 < D$ and $\lceil (D - 3\eta + 1)/2 \rceil \ge \lceil D_0 / 4 \rceil = t_*$. Putting $D_i := D_0 + i(\eta + 1)$ ($0 \le i \le N$), repeated application of Lemma~\ref{lem:bootstrap} shows that $\Delta(t) \ge D_i$ for all $t \ge s_i$. Since $r \ge s_N$ and $\log_2 r \ge 2^{69}$,
\[
  \Delta(r) \ge D_N > N(\eta + 1) > \left(\frac{\log_2 r}{8} - 1\right)\frac{P}{5} > \frac{0.99 \cdot 0.9}{40}\, c_K \prod_{j=1}^{K+1} \log_2^{(j)} r > \frac{c_K}{48}\prod_{j=1}^{K+1} \log_2^{(j)} r,
\]
completing the induction. Finally, for every $r > T_5 = 2^{65536}$, $m := \log_2^*(r) \ge 6$ satisfies $r > T_{m-1} = T_{(m-5)+4} > R_{m-5}$, so the bound applies at $K = m - 5$; every factor satisfies $\log_2^{(j)}(r)/48 \ge \log_2^{(K)}(r)/48 > T_4/48 = 65536/48 > 1365$.

(4) For any $3$-tensor $T \in F^{a \times b \times c}$ with $L := M(F^a)$ and $\crk(L) = r$, Lemma~\ref{lem:field-invariance} provides an $F$-defined $(p^*, q^*)$-compression of $L$ with $p^* + q^* = \ncrk(L)$; adapted $F$-bases cover $T$ by $p^* + q^*$ slices over $F$, so $\SR_F(T) \le \ncrk(L)$ and parts~(1)--(3) give the stated bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multilinear-ub}]
(1) Pick a nonzero entry $M_{i_0, j_0} \in \cM_d \setminus \{0\}$. In the $\Z_{\ge 0}^d$-graded UFD $R := F[x_1, \dots, x_d]$, every $2 \times 2$ minor of $M$ vanishes, so $M_{i, j}\, M_{i_0, j_0} = M_{i, j_0}\, M_{i_0, j}$ for all $i, j$. Set $g := \gcd_{1 \le i \le a} M_{i, j_0} \in R$. Since every entry $M_{i, j_0}$ is multihomogeneous of multidegree $\mathbf{1} := (1, \dots, 1)$ and every divisor of a multihomogeneous polynomial in $R$ is multihomogeneous, $g$ has multidegree $\mathbf{1}_{\bar{S}}$ for some subset $S \subseteq [d]$, and the quotients $\tilde{u}_i := M_{i, j_0}/g \in \cM_S$ satisfy $\gcd_i \tilde{u}_i = 1$. Canceling $g \neq 0$ gives $M_{i, j}\,\tilde{u}_{i_0} = \tilde{u}_i\, M_{i_0, j}$ for all $i, j$; since $\gcd_i \tilde{u}_i = 1$, $\tilde{u}_{i_0}$ divides $M_{i_0, j}$ in $R$. Setting $\tilde{v}_j := M_{i_0, j}/\tilde{u}_{i_0} \in \cM_{\bar{S}}$ yields $M = \tilde{u}\,\tilde{v}^T$, so $\PR_F(M) = 1$.

(2) First we prove the multilinear partition-rank upper bound. By assumption, there exists $p = (p_1, \dots, p_d) \in \prod_{i=1}^d F^{n_i}$ with $\rank_F M(p) = r$. Applying $F$-linear row and column transformations, we may assume $M(p) = \bigl(\begin{smallmatrix} I_r & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$, and write $M(x) = \bigl(\begin{smallmatrix} A(x) & B(x) \\ C(x) & D(x) \end{smallmatrix}\bigr)$ with $A(x)$ of size $r \times r$. Expand the shifted matrix by multidegree:
\[
  M(p + x) = \sum_{S \subseteq [d]} M_S(x_S), \qquad M_S(x_S) := M\bigl((x_i)_{i \in S},\; (p_j)_{j \notin S}\bigr),
\]
where each $M_S = \bigl(\begin{smallmatrix} A_S & B_S \\ C_S & D_S \end{smallmatrix}\bigr)$ is an $\cM_{|S|}$-matrix with $A_\emptyset = I_r$, $B_\emptyset = 0$, $C_\emptyset = 0$, $D_\emptyset = 0$, and $M_{[d]} = M$.

Because $\CR(M) = r$, every $(r + 1) \times (r + 1)$ minor of $M(p + x)$ vanishes identically in $F[x_1, \dots, x_d]$. Since $A(p + x) \in I_r + (x_1, \dots, x_d)$ is invertible in $\Mat_{r \times r}(F[[x_1, \dots, x_d]])$, every entry of the formal Schur complement $D(p + x) - C(p + x)\, A(p + x)^{-1}\, B(p + x)$ vanishes; thus
\begin{equation}\label{eq:formal-schur}
  D(p + x) = C(p + x)\, A(p + x)^{-1}\, B(p + x)
\end{equation}
in $\Mat_{(a - r) \times (b - r)}(F[[x_1, \dots, x_d]])$. For each $i \in [d]$, extracting the component of~\eqref{eq:formal-schur} of degree $2$ in $x_i$ and $0$ in all $x_j$ ($j \neq i$) shows that $0 = C_{\{i\}}(x_i)\, I_r\, B_{\{i\}}(x_i)$, so $C_{\{i\}} B_{\{i\}} \equiv 0$; setting $a_i := \crk(B_{\{i\}})$ and $b_i := \crk(C_{\{i\}})$, we obtain $a_i + b_i \le r$. Extracting the multidegree-$\mathbf{1}$ component of~\eqref{eq:formal-schur} and grouping by the subset $S$ of modes contributed by $C$ (necessarily $\emptyset \neq S \subsetneq [d]$ because $B_\emptyset = C_\emptyset = 0$) shows that
\[
  D(x) = \sum_{\emptyset \neq S \subsetneq [d]} C_S(x_S) \cdot \bigl(A(p + x)^{-1} B(p + x)\bigr)_{[d] \setminus S},
\]
where $(\cdot)_T$ denotes the multidegree-$\mathbf{1}_T$ component in $F[[x_1, \dots, x_d]]$. Whenever $[d] \setminus S = \{i\}$, the unique multidegree-$\mathbf{e}_i$ term of $A(p + x)^{-1} B(p + x)$ is $B_{\{i\}}(x_i)$.

To bound $\PR_F(M)$, rows $1, \dots, r$ cover $A$ and $B$ ($r$ outer products of type $\emptyset$) and columns $1, \dots, r$ cover $C$ ($r$ outer products of type $[d]$), costing $2r$. Any product $P(x_S)\, Q(x_{\bar{S}})$ with inner dimension $r$ trivially has $\PR_F(PQ) \le r$. When $S = \{i\}$, $P = C_{\{i\}}(x_i)$ is an $\cM_1$-matrix over $F$; by Lemma~\ref{lem:field-invariance}, it admits an $F$-defined $(p_0, q_0)$-compression with $p_0 + q_0 = \ncrk(C_{\{i\}}) \le M(b_i)$, which covers $C_{\{i\}} Q$ with $p_0$ row outer products (type $\emptyset$) and $q_0$ outer products of type $\{i\}$, so $\PR_F(C_{\{i\}} Q) \le \min(r, M(b_i))$. Symmetrically, when $\bar{S} = \{i\}$, $\PR_F(C_{[d] \setminus \{i\}} B_{\{i\}}) \le \min(r, M(a_i))$. Note also that $M$ is strictly increasing ($M(t + 1) \ge M(t) + 1$ by taking a direct sum in independent variables with the $1 \times 1$ space $E_{11}$).
\begin{itemize}[leftmargin=2em]
  \item For $d = 2$, $D(x_1, x_2) = C_{\{1\}} B_{\{2\}} + C_{\{2\}} B_{\{1\}}$. Setting $x := \min(b_1, a_2)$ and $y := \min(b_2, a_1)$ gives $x + y \le b_1 + a_1 \le r$ and $\PR_F(M) \le 2r + \min(r, M(x)) + \min(r, M(y)) \le 4r - \delta_M(r)$.
  \item For $d \ge 3$, the $d$ singletons $\{i\}$ and $d$ co-singletons $[d] \setminus \{i\}$ are $2d$ pairwise distinct nonempty proper subsets of $[d]$. Each of the remaining $2^d - 2 - 2d$ subsets contributes at most $r$, while each pair $(\{i\}, [d] \setminus \{i\})$ contributes at most $\min(r, M(b_i)) + \min(r, M(a_i)) \le 2r - \delta_M(r)$. Summing gives $\PR_F(M) \le 2^d r - d\,\delta_M(r)$.
\end{itemize}

It remains to establish the lower bounds on $\delta_M(r)$. Put $H(0) := 0$, $H(4) := 6$, $H(5) := 7$, $H(8) := 13$, and $H(t) := t + H(\lfloor t/2 \rfloor)$ otherwise, so $M(t) \le H_{12}(t) \le H(t) \le 2t - s_2(t)$ and $\delta_M(r) \ge \delta_H(r) := 2r - \max_{x + y \le r}(\min(r, H(x)) + \min(r, H(y)))$. By monotonicity of $M$ and $H$, we may assume $x + y = r$ and $0 \le x \le y$. Since $s_2(x) + s_2(y) \ge s_2(r)$, we have $\min(r, H(x)) + \min(r, H(y)) \le 2r - s_2(r)$, so $\delta_M(r) \ge \delta_H(r) \ge s_2(r)$. If $r = 2^k \ge 2$, then $x = 0$ gives $r \le 2r - 2$ and $x \ge 1$ gives $s_2(x) + s_2(y) \ge 2$, so $\delta_M(r) \ge \delta_H(r) \ge \max(2, s_2(r))$. Since $(H(0), \dots, H(15)) = (0, 1, 3, 4, 6, 7, 10, 11, 13, 15, 17, 18, 22, 23, 25, 26)$, direct evaluation over $0 \le x \le r/2$ gives $\delta_H(8, \dots, 15) = (4, 5, 4, 5, 4, 5, 5, 5)$.

For $r = 2^k$ with $k \ge 4$: $x = 0$ yields $r \le 2r - 16$, and $x = y = 2^{k-1} \ge 8$ satisfies $H(x) + H(y) = 2(r - 3) = 2r - 6$. For $1 \le x < 2^{k-1}$, let $2^a$ be the lowest $1$-bit of $x$ ($0 \le a \le k - 2$); then $s_2(x) + s_2(y) = k - a + 1$.
\begin{itemize}[leftmargin=2em]
  \item If $a \le k - 5$, then $H(x) + H(y) \le 2r - 6$.
  \item If $a = k - 2$, then $x = r/4$ and $y = 3r/4 \ge 12$, so $H(y) \ge 2y - 2 = \frac{3}{2} r - 2 > r$ and $\min(r, H(x)) + \min(r, H(y)) \le (r/2 - 1) + r = 2r - (r/2 + 1) \le 2r - 9$.
  \item If $a = k - 3$, then either $(x, y) = (r/8, 7r/8)$ (with sum at most $(r/4 - 1) + r \le 2r - 13$) or $(x, y) = (3r/8, 5r/8)$, where $H(y) = \frac{5}{4} r - 3 > r$ (as $r \ge 16$) and $H(x) = \frac{3}{4} r - 2$, so the sum is $\frac{7}{4} r - 2 = 2r - (r/4 + 2) \le 2r - 6$.
  \item If $a = k - 4$, then $x = u \cdot 2^{k-4}$ with $u \in \{1, 3, 5, 7\}$. For $u \in \{1, 3, 5\}$, $y \ge \frac{11}{16} r$ satisfies $H(y) \ge \frac{11}{8} r - 4 > r$ and $H(x) \le \frac{5}{8} r - 1$, so the sum is at most $2r - (3r/8 + 1) \le 2r - 7$. For $u = 7$, $y = 9 \cdot 2^{k-4} \in [4 \cdot 2^{k-3}, 6 \cdot 2^{k-3})$ has $I(y; 4, 6) = 1$ and $s_2(y) = 2$, so $H(y) = \frac{9}{8} r - 3$, while $H(x) = \frac{7}{8} r - 3$; thus $H(x) + H(y) = 2r - 6$.
\end{itemize}
Hence $\delta_M(2^k) \ge \delta_H(2^k) = 6$ for every $k \ge 4$.

Finally, let $r \ge 4$ and set $t := \lfloor (\log_2 r)/3 \rfloor$. If $x \le r/4$, then $\min(r, M(x)) + \min(r, M(y)) \le 2x + r \le 2r - r/2$; moreover, $r/2 \ge 2t + 1$ holds directly for $4 \le r \le 63$ and follows from $r/2 > \frac{2}{3}\log_2 r + 1$ for $r \ge 64$. Assume $x > r/4$:
\begin{itemize}[leftmargin=2em]
  \item If $4 \le r \le 7$ ($t = 0$), $\delta_M(r) \ge \delta_H(r) \ge 2 > 1$.
  \item If $8 \le r \le 15$ ($t = 1$), $\delta_M(r) \ge \delta_H(r) \ge 4 > 3$.
  \item If $16 \le r \le 63$ ($t = 1$), $x > 4$ gives $x \ge 5$ and hence $\Delta(x) \ge 2$ (by Theorem~\ref{thm:log-gap}(1)), while $y \ge 8$ gives $\Delta(y) \ge 3$, so $\Delta(x) + \Delta(y) \ge 5 > 3 = 2t + 1$.
  \item If $r \ge 64$ ($t \ge 2$), then $x \ge 17 \ge 7$ with $\log_2 x > \log_2 r - 2$ and $y \ge 32 \ge 7$ with $\log_2 y \ge \log_2 r - 1$. Using $\lfloor u \rfloor + 2 > u + 1$ in Theorem~\ref{thm:log-gap}(2) gives
  \[
    \Delta(x) + \Delta(y) > \left(\frac{\log_2 x}{3} + 1\right) + \left(\frac{\log_2 y}{3} + 1\right) > \frac{2\log_2 r - 3}{3} + 2 = \frac{2}{3}\log_2 r + 1 \ge 2t + 1.
  \]
\end{itemize}
Therefore $\delta_M(r) \ge 2\lfloor (\log_2 r)/3 \rfloor + 1 > \frac{2}{3}\log_2 r - 1$ for every $r \ge 4$.

For the super-logarithmic lower bound on $\delta_M(r)$, fix $K \ge 1$ and $r \ge 4 R_K$, and put $u_j := \log_2^{(j)}(r)$ for $1 \le j \le K + 1$. As above, monotonicity of $M$ lets us take $x + y = r$ with $0 \le x \le y$. If $x \le r/4$, then $\min(r, M(x)) + \min(r, M(y)) \le 2x + r \le 2r - r/2$. Because $r \ge 4 R_K \ge 2^{66}$, we have $u_1 \ge 66$, $u_K \ge 64$, and $u_{K+1} \ge 6$. Since $\log_2 u < u/2$ for every $u \ge 6$, we have $u_{j+1} < u_j / 2$ for $1 \le j \le K$, and therefore
\[
  \log_2\!\left(\prod_{j=1}^{K} u_j\right) = \sum_{j=2}^{K+1} u_j < 2 u_2 = 2\log_2 u_1 < u_1 - 1,
\]
whence $c_K \prod_{j=1}^K u_j < \prod_{j=1}^K u_j < r/2$. If $x > r/4$, then $y \ge x \ge r/4 \ge R_K$, so Theorem~\ref{thm:log-gap}(3) yields $\Delta(x) + \Delta(y) \ge 2 c_K \prod_{j=1}^K v_j$ with $v_j := \log_2^{(j)}(r/4)$. Since $v_1 = u_1 - 2 \ge \frac{64}{66} u_1 > \frac{1}{2} u_1$, we have $v_2 > u_2 - 1$ and inductively $v_j \ge u_j - 1$ for $2 \le j \le K$. At $K = 1$, $v_1/u_1 \ge 64/66 > 1/2$. For $K \ge 2$, $\log_2^{(K)}(R_K) \ge 69$ gives $u_K \ge 69$, $u_{K-1} \ge 2^{69}$, and $u_{j-1} \ge 2 u_j$, so
\[
  \prod_{j=1}^{K} \frac{v_j}{u_j} \ge \frac{64}{66}\prod_{j=2}^{K}\left(1 - \frac{1}{u_j}\right) \ge \frac{64}{66}\left(1 - \frac{1}{69} - \frac{1}{2^{68}}\right) > \frac{1}{2},
\]
and hence $\Delta(x) + \Delta(y) > c_K \prod_{j=1}^K u_j$. Combining both cases establishes $\delta_M(r) \ge c_K \prod_{j=1}^K \log_2^{(j)} r$.
\end{proof}

\section{Dimension-Dependent Bounds}\label{sec:dim-bounds}

We now prove Theorem~\ref{thm:dim-bounds}, beginning with dimensions $m \le 3$, then the $3$-dimensional column-span inequality, and finally dimension $m = 4$ (including the sharper bound at $r = 6$).

\begin{proof}[Proof of Theorem~\ref{thm:dim-bounds}]
(1) If $\dim_F(L) \le 1$, then $\ncrk(L) = \crk(L)$ trivially. If $\dim_F(L) = 2$, write $L_{\overline{F}} = \mathrm{span}(A_1, A_2)$. By the Kronecker canonical form over the algebraically closed field $\overline{F}$ (valid in arbitrary characteristic~\cite[Ch.~XII]{Gan59}), the pencil $s A_1 + t A_2$ is $\GL_c(\overline{F}) \times \GL_b(\overline{F})$-equivalent to a direct sum of a zero block, finite regular blocks $s I_k + t J_k(\lambda)$ (size $k \times k$), infinite regular blocks $t I_k + s J_k(0)$ (size $k \times k$), right-singular blocks $L_\epsilon$ (size $\epsilon \times (\epsilon + 1)$), and left-singular blocks $L_\eta^T$ (size $(\eta + 1) \times \eta$). Each summand $B_i$ satisfies $\ncrk(B_i) = \crk(B_i)$ ($k$, $k$, $\epsilon$, and $\eta$ respectively). Because $\crk$ is additive and $\ncrk$ is subadditive (via the union of block compressions) on direct sums sharing $(s, t)$, we obtain $\crk(L) \le \ncrk(L) \le \sum_i \ncrk(B_i) = \sum_i \crk(B_i) = \crk(L)$.

(2) Let $\dim_F(L) \le 3$ and $r := \crk(L) \ge 1$ (for $r = 0$, $\ncrk(L) = 0$). If $b = r$ or $c = r$, then $\ncrk(L) \le r \le \lfloor \frac{3}{2} r \rfloor$. Otherwise put $A = \diag(I_r, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$ in $L_{\overline{F}}$. Since $Q(A) = 0$ and $R(A) = 0$, both $Q(L_{\overline{F}})$ and $R(L_{\overline{F}})$ have dimension at most $2$. Part~(1) yields $\ncrk(Q) = r_Q$ and $\ncrk(R) = r_R$, so Lemma~\ref{lem:higher-id}(2) gives $\ncrk(L) \le r + \min(r_Q, r_R) \le r + \lfloor r/2 \rfloor = \lfloor \frac{3}{2} r \rfloor$.

For exactness over every field $F$: take $\{0\}$ at $r = 0$, and $\{(u)\}$ at $r = 1$. For even $r = 2k$ ($k \ge 1$), the $3$-dimensional space $\{\Alt_3(u, s, t) \otimes I_k : u, s, t \in F\}$ has $\crk = 2k$, and substituting $(S_0, S_{-1}, S_1)$ for $(u, s, t)$ produces a $2 \times 2$ blow-up equivalent via signed permutation matrices to $B_1 \otimes I_k$, which has full rank $6k$ over every field (Theorem~\ref{thm:tight-2d}(3)), so $\ncrk = 3k$. For odd $r = 2k + 1$ ($k \ge 1$), the $3$-dimensional block-diagonal space in shared variables $\{\diag(\Alt_3(u, s, t) \otimes I_k,\, u) : u, s, t \in F\}$ has $\crk = 2k + 1$, and substituting $(S_0, S_{-1}, S_1)$ for $(u, s, t)$ produces a $2 \times 2$ blow-up equivalent via signed permutation matrices to $\diag(B_1 \otimes I_k,\, I_2)$, which has full rank $6k + 2$ over every field, whence $\ncrk = 3k + 1 = \lfloor \frac{3}{2} r \rfloor$. Thus $\alpha_F(3) = 3/2$.

(3) If $r_Q = 0$, both sides vanish. Assume $r_Q \ge 1$. Padding $Q$ with zero rows and columns leaves $\dim Q, r_Q, \ncrk(Q), d_Q$ unchanged, so we may assume $b, c > r_Q$. Pick $A \in Q$ of rank $r_Q$ with $A = \diag(I_{r_Q}, 0)$ and write $X = \bigl(\begin{smallmatrix} P_Q(X) & Q_Q(X) \\ R_Q(X) & 0 \end{smallmatrix}\bigr)$, where $\dim Q_Q(Q) \le 2$ and $\dim R_Q(Q) \le 2$.

Put $R_Q(Q)$ into Kronecker canonical form over $\overline{F}$ via row operations on rows $> r_Q$ and conjugation on rows and columns $1, \dots, r_Q$ (preserving $I_{r_Q}$). Degenerate cases fit the same parametrization: if $R_Q \equiv 0$, take $m_{\mathrm{reg}} = m_1 = m_2 = r_1 = r_2 = 0$ and $z_0 = r_Q$; if $\dim R_Q(Q) = 1$, write $R_Q(X) = y(X) M_0$ as a pencil $y M_0 + z \cdot 0$ with $m_{\mathrm{reg}} = \rank(M_0)$, $m_1 = m_2 = r_1 = r_2 = 0$, and $z_0 = r_Q - \rank(M_0)$. In general, $R_Q(Q)$ decomposes into:
\begin{itemize}[leftmargin=2em]
  \item regular blocks (finite and infinite), of total size $m_{\mathrm{reg}} \times m_{\mathrm{reg}}$ and rank $m_{\mathrm{reg}}$;
  \item $m_2$ left-singular blocks $L_{\eta_j}^T$ ($\eta_j \ge 1$), of total size $(r_2 + m_2) \times r_2$ and rank $r_2 := \sum_{j=1}^{m_2} \eta_j \ge m_2$;
  \item $m_1$ right-singular blocks $L_{\epsilon_i}$ ($\epsilon_i \ge 1$), of total size $r_1 \times (r_1 + m_1)$ and rank $r_1 := \sum_{i=1}^{m_1} \epsilon_i \ge m_1$;
  \item $z_0$ zero columns and $z_{\mathrm{row}} \ge 0$ zero rows.
\end{itemize}
Then $r_Q = m_{\mathrm{reg}} + r_2 + r_1 + m_1 + z_0$, $\crk(R_Q) = m_{\mathrm{reg}} + r_2 + r_1$, and $\dim \mathrm{span}\{\im R_Q(X)\} = m_{\mathrm{reg}} + r_2 + m_2 + r_1$, so
\[
  d_Q \le r_Q + \dim \mathrm{span}\{\im R_Q(X)\} = 2 m_{\mathrm{reg}} + 2 r_2 + m_2 + 2 r_1 + m_1 + z_0.
\]
Partition $\{1, \dots, r_Q\} = I_{\mathrm{inj}} \sqcup I_{\mathrm{rest}}$, where $I_{\mathrm{inj}}$ indexes the $m_{\mathrm{reg}} + r_2$ columns of $R_{\mathrm{reg}} \oplus R_{\mathrm{left}}$ and $I_{\mathrm{rest}}$ indexes the remaining $r_1 + m_1 + z_0$ columns (those of $R_{\mathrm{right}}$ together with the $z_0$ zero columns). Set $r_{Q_Q} := \crk(Q_Q)$.

First, $R_Q Q_Q \equiv 0$ gives $r_{Q_Q} \le r_Q - \crk(R_Q) = m_1 + z_0$. Since $\dim(Q_Q) \le 2$, part~(1) gives $\ncrk(Q_Q) = r_{Q_Q}$, and Lemma~\ref{lem:higher-id}(2) yields $\ncrk(Q) \le r_Q + r_{Q_Q} \le r_Q + m_1 + z_0$, i.e.,
\begin{equation}\label{eq:3dim-I}
  2 r_Q - \ncrk(Q) \ge r_Q - m_1 - z_0 = m_{\mathrm{reg}} + r_2 + r_1.
\end{equation}

Second, the rows of $R_{\mathrm{reg}} \oplus R_{\mathrm{left}}$ are supported in $I_{\mathrm{inj}}$ and have full column rank $|I_{\mathrm{inj}}|$ over $\overline{F}(Q)$, hence are generically injective on $\overline{F}^{I_{\mathrm{inj}}}$. From $R_Q Q_Q \equiv 0$ on these rows, $Q_{Q,\, I_{\mathrm{inj}}} \equiv 0$; from $R_Q P_Q Q_Q \equiv 0$ (Lemma~\ref{lem:higher-id}(1)) on these rows, $P_{I_{\mathrm{inj}},\, I_{\mathrm{rest}}}\, Q_{Q,\, I_{\mathrm{rest}}} \equiv 0$. Together with $R_{\mathrm{right}}\, Q_{Q,\, I_{\mathrm{rest}}} \equiv 0$, the stacked matrix space
\[
  M_{\mathrm{stack}}(X) := \begin{pmatrix} P_{I_{\mathrm{inj}},\, I_{\mathrm{rest}}}(X) \\ R_{\mathrm{right}}(X) \end{pmatrix}
\]
satisfies $M_{\mathrm{stack}}(X)\, Q_{Q,\, I_{\mathrm{rest}}}(X) \equiv 0$ inside $\overline{F}^{I_{\mathrm{rest}}}$. Because $I_{\mathrm{inj}} \cap I_{\mathrm{rest}} = \emptyset$ and $A = \diag(I_{r_Q}, 0)$, both $P_{I_{\mathrm{inj}},\, I_{\mathrm{rest}}}(A) = 0$ and $R_{\mathrm{right}}(A) = 0$, so $\dim M_{\mathrm{stack}}(Q) \le 2$. By part~(1), $\ncrk(M_{\mathrm{stack}}) = \crk(M_{\mathrm{stack}}) \le |I_{\mathrm{rest}}| - r_{Q_Q} = r_1 + m_1 + z_0 - r_{Q_Q}$.

Let $(U_M, V_M)$ be the row and column basis changes realizing a minimal compression of $M_{\mathrm{stack}}$, acting on rows $I_{\mathrm{inj}} \cup \text{rows}(R_{\mathrm{right}})$ and columns $I_{\mathrm{rest}}$. Because both $I_{\mathrm{inj}} \times \{\text{columns} > r_Q\} = Q_{Q,\, I_{\mathrm{inj}}} = 0$ and $\text{rows}(R_{\mathrm{right}}) \times \{\text{columns} > r_Q\} = 0$, applying $U_M$ preserves the zero block in $\{\text{columns} > r_Q\}$. Likewise, applying $V_M$ on $I_{\mathrm{rest}}$ preserves $(R_{\mathrm{reg}} \oplus R_{\mathrm{left}}) \times I_{\mathrm{rest}} = 0$ and $(\text{zero rows of } R_Q) \times I_{\mathrm{rest}} = 0$. Therefore, taking columns $I_{\mathrm{inj}}$, rows $I_{\mathrm{rest}}$, and the minimal compression of $M_{\mathrm{stack}}$ under $(U_M, V_M)$ covers every nonzero block of $Q$; the remaining uncovered blocks are $(R_{\mathrm{reg}} \oplus R_{\mathrm{left}}) \times (I_{\mathrm{rest}} \cup \{\text{columns} > r_Q\})$, the zero rows of $R_Q$, $(I_{\mathrm{inj}} \cup \text{rows}(R_{\mathrm{right}})) \times \{\text{columns} > r_Q\}$, and the zero block of $M_{\mathrm{stack}}$, all of which vanish. This yields
\[
  \ncrk(Q) \le |I_{\mathrm{inj}}| + |I_{\mathrm{rest}}| + \ncrk(M_{\mathrm{stack}}) \le r_Q + r_1 + m_1 + z_0 - r_{Q_Q}.
\]
Averaging with $\ncrk(Q) \le r_Q + r_{Q_Q}$ cancels $r_{Q_Q}$ and gives
\begin{equation}\label{eq:3dim-II}
  2 r_Q - \ncrk(Q) \ge r_Q - \frac{r_1 + m_1 + z_0}{2} = m_{\mathrm{reg}} + r_2 + \frac{r_1 + m_1 + z_0}{2}.
\end{equation}
Adding~\eqref{eq:3dim-I} to twice~\eqref{eq:3dim-II} and using $m_2 \le r_2$, we obtain
\[
  3\bigl(2 r_Q - \ncrk(Q)\bigr) \ge 3 m_{\mathrm{reg}} + 3 r_2 + 2 r_1 + m_1 + z_0 \ge 2 m_{\mathrm{reg}} + 2 r_2 + m_2 + 2 r_1 + m_1 + z_0 \ge d_Q.
\]
Applying the same bound to $Q^T$ proves $d_Q^{\mathrm{row}} \le 3(2 r_Q - \ncrk(Q))$. Sharpness is witnessed by $\{(x, y, z)^T\}$ ($r_Q = 1, \ncrk = 1, d_Q = 3$), $\Alt_3$ ($r_Q = 2, \ncrk = 3, d_Q = 3$), and the direct sum in shared variables $\{\Alt_3(u, s, t) \oplus (u, s, t)^T\}$ ($r_Q = 3$, $d_Q = 6$, and $\ncrk = 4$, since substituting $(S_0, S_{-1}, S_1)$ for $(u, s, t)$ yields a $2 \times 2$ blow-up equivalent via signed permutation matrices to $B_1 \oplus (S_0, S_{-1}, S_1)^T$ of rank $8$).

(4) Let $L \subseteq \Mat_{c \times b}(F)$ satisfy $\dim_F(L) \le 4$ and $r := \crk(L) \ge 1$. Pass to $L_{\overline{F}}$ via Lemma~\ref{lem:field-invariance} and set $N := \ncrk(L_{\overline{F}}) - r$. If $N \le 0$, then $\ncrk(L) \le r \le \frac{5}{3} r$. Assume $N \ge 1$ (so $b, c \ge r + N > r$), choose $A = \diag(I_r, 0)$ in $L_{\overline{F}}$, and write $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, where $\dim Q, \dim R \le 3$, $r_Q + r_R \le r$, $\ncrk(Q) \ge N$, and $\ncrk(R) \ge N$. Put $d_Q := \dim \mathrm{span}\{\im Q(B)\}$ and $d_R := \dim \mathrm{span}\{\row R(B)\}$ inside $\overline{F}^r$ and $(\overline{F}^r)^\vee$.

Applying part~(3) to $Q$ and $R^T$ gives $d_Q \le 3(2 r_Q - N)$ and $d_R \le 3(2 r_R - N)$, hence
\begin{equation}\label{eq:alpha4-ub}
  d_Q + d_R \le 6(r_Q + r_R) - 6 N.
\end{equation}
On the other hand, put $E_R := W_R^\perp \subseteq \overline{F}^r$ ($\dim E_R = r - d_R$, with $d_R \ge \ncrk(R) \ge N \ge 1$) and let $\overline{Q}$ be the projection of $Q$ modulo $E_R$ ($\dim \overline{Q} \le 3$). For every $B$ in the nonempty Zariski-open set $\{\rank R(B) = r_R\}$, both $\im Q(B)$ and $E_R$ lie in $\ker R(B)$, so $\rank \overline{Q}(B) \le \dim(\ker R(B)/E_R) = d_R - r_R$; by Zariski density, $\crk(\overline{Q}) \le d_R - r_R$. Lifting a minimal compression of $\overline{Q}$ adds $r - d_R$ rows, so $\ncrk(\overline{Q}) \ge \ncrk(Q) - (r - d_R) \ge N - r + d_R$ (and since $\ncrk(\overline{Q}) \ge 0$, $-\ncrk(\overline{Q}) \le -(N - r + d_R)$ regardless of sign). Applying part~(3) to $\overline{Q}$ yields
\[
  d_Q \le (r - d_R) + d(\overline{Q}) \le (r - d_R) + 3\bigl(2(d_R - r_R) - (N - r + d_R)\bigr) = 4 r + 2 d_R - 6 r_R - 3 N.
\]
Symmetrically, $d_R \le 4 r + 2 d_Q - 6 r_Q - 3 N$. Adding gives $d_Q + d_R \le 8 r + 2(d_Q + d_R) - 6(r_Q + r_R) - 6 N$, or equivalently
\begin{equation}\label{eq:alpha4-lb}
  6(r_Q + r_R) + 6 N - 8 r \le d_Q + d_R.
\end{equation}
Combining~\eqref{eq:alpha4-lb} and~\eqref{eq:alpha4-ub} cancels $6(r_Q + r_R)$ and $d_Q + d_R$ identically; we obtain $12 N \le 8 r$, so $\ncrk(L) = r + N \le \frac{5}{3} r$ and $\alpha_F(4) \le \frac{5}{3}$. For $m \ge 5$, Lemma~\ref{lem:higher-id}(2) gives $\alpha_F(m) \le 1 + \frac{1}{2}\alpha_F(m - 1)$ (because $\dim Q, \dim R \le m - 1$), and induction from $\alpha_F(4) \le 2 - \frac{1}{3}$ yields $\alpha_F(m) \le 2 - \frac{1}{3 \cdot 2^{m - 4}}$. For the lower bound, setting $p := \lceil m/2 \rceil - 1 \ge 1$ gives $2p + 1 \le m$, and $X(p, 2p+1)$ has dimension $2p + 1 \le m$ and ratio $(2p+1)/(p+1) = 2 - 1/\lceil m/2 \rceil$ over every field $F$ by Theorem~\ref{thm:tight-2d}(3).

It remains to show that $\dim_F(L) \le 4$ and $\crk(L) = 6$ imply $\ncrk(L) \le 9$ (exactness is witnessed by $\{\Alt_3(u, s, t) \otimes I_3\}$). Suppose for contradiction that $\ncrk(L_{\overline{F}}) = 10$. Put $A = \diag(I_6, 0)$ and $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$ ($\dim Q, \dim R \le 3$). From $10 \le 6 + \min(\ncrk(Q), \ncrk(R))$ and part~(2), we obtain $r_Q = r_R = 3$ and $\ncrk(Q) = \ncrk(R) = 4$. As in the $r = 12$ proof of Proposition~\ref{prop:m8-m12}, we get $d_Q = d_R = 6$, every minimal compression of $R$ lies in $\{(4, 0), (1, 3)\}$, and symmetrically every minimal compression of $Q$ lies in $\{(0, 4), (3, 1)\}$. Hence either $R$ admits a $(1, 3)$-compression (Branch~1), or $Q$ admits a $(3, 1)$-compression (handled by applying Branch~1 to $L_{\overline{F}}^T$), or $Q$ admits only $(0, 4)$-compressions (Branch~2).

\emph{Branch 1 ($R$ admits a $(1, 3)$-compression).} Write $R = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ R_{21} & 0 \end{smallmatrix}\bigr)$ ($1$ row in $R_1$, $3$ columns in $R_{21}$) and $Q = \bigl(\begin{smallmatrix} Q_1 \\ Q_2 \end{smallmatrix}\bigr)$ ($3$ rows each). Then $\ncrk(R_{21}) = 3$. We cannot have $\crk(R_{21}) = 3$, since otherwise $Q_1 \equiv 0$ and $d_Q \le 3 < 6$; hence $\crk(R_{21}) = 2$ and $R_{21}$ is full $\Alt_3(u, s, t)$ in rows $\{8, 9, 10\}$ and columns $\{1, 2, 3\}$ for linearly independent $u, s, t \in L_{\overline{F}}^\vee$ vanishing at $A$. Since $\dim L_{\overline{F}} \le 4$ and $A \neq 0$, we have $\dim L_{\overline{F}} = 4$ and $L_{\overline{F}}^\vee = \mathrm{span}(w, u, s, t)$ with $w(A) = 1$.

Put $k(B) := (s(B), t(B), -u(B))^T$. By Lemma~\ref{lem:alt3-syz}, $R_{21} Q_1 \equiv 0$ implies that every column of $Q_1$ is a scalar multiple of $k(B)$. After column operations on $Q$, only one column of $Q_1$ (say column $10$ of $B$) equals $k(B)$, while the remaining columns vanish on rows $\{1, 2, 3\}$ and form $Q'_2$ in rows $\{4, 5, 6\}$ with $\crk(Q'_2) \le r_Q - 1 = 2$ and $\ncrk(Q'_2) \ge 4 - 1 = 3$. Thus $Q'_2$ is full $\Alt_3$ in rows $\{4, 5, 6\}$ and columns $\{7, 8, 9\}$, say $Q'_2(B) = \Alt_3(u', s', t')$ with $k' := (s', t', -u')^T = H k$ for some $H \in \GL_3(\overline{F})$. Over $\Z$ (hence over every field $\overline{F}$), $x^T \Alt_3(k) y = -\det[k, x, y]$. Set $U := H^T$ on rows $\{4, 5, 6\}$, $(H^T)^{-1}$ on columns $\{4, 5, 6\}$, and $V := (\det H)^{-1} H$ on columns $\{7, 8, 9\}$; this preserves $I_6$, $R_{21}$, the zero block of $R$ in columns $\{4, 5, 6\}$, and $Q_1$, and gives
\[
  x^T \bigl(U\,\Alt_3(H k)\, V\bigr) y = -(\det H)^{-1}\det[H k,\, H x,\, H y] = -\det[k, x, y] = x^T \Alt_3(k) y,
\]
aligning $Q'_2(B)$ with $\Alt_3(u(B), s(B), t(B))$. From $R Q \equiv 0$ on row $7$ (columns $\{4, 5, 6\}$) and Lemma~\ref{lem:alt3-syz}, we have $R_{12}(B) = \gamma\, k(B)^T$ for some $\gamma \in \overline{F}$.

Write $P = \bigl(\begin{smallmatrix} P_{11} & P_{12} \\ P_{21} & P_{22} \end{smallmatrix}\bigr)$ ($3 \times 3$ blocks). Since $P_{12}(A) = 0$, every entry of $P_{12}(B)$ is a linear form in $(u, s, t)$ alone. Setting $A_0 := \Alt_3(u, s, t)$, extracting rows $\{8, 9, 10\}$ and columns $\{7, 8, 9\}$ of $R P Q \equiv 0$ shows that
\[
  A_0(u, s, t)\, P_{12}(u, s, t)\, A_0(u, s, t) \equiv 0
\]
in $\overline{F}[u, s, t]$. We claim that every $X = u X_u + s X_s + t X_t \in \Mat_{3 \times 3}(\overline{F}[u, s, t]_1)$ satisfying $A_0 X A_0 \equiv 0$ has the form $X = \mathbf{a}' k^T + k \mathbf{w}^T$ for constant vectors $\mathbf{a}', \mathbf{w} \in \overline{F}^3$. Indeed, the $u^3$-, $s^3$-, and $t^3$-coefficients of $A_0 X A_0 \equiv 0$ annihilate the top-left $2 \times 2$ block of $X_u$, the bottom-right $2 \times 2$ block of $X_s$, and the $\{1, 3\} \times \{1, 3\}$ submatrix of $X_t$, so $x_{11} = c_1 s$, $x_{22} = c_2 t$, and $x_{33} = -c_3 u$. Setting $\mathbf{a} := (c_1, c_2, c_3)^T$ and $Y := X - \mathbf{a} k^T$, since $k^T A_0 = 0$ we retain $A_0 Y A_0 \equiv 0$ and the same zero constraints on $Y_u, Y_s, Y_t$, with $y_{11} = y_{22} = y_{33} \equiv 0$. Expanding the diagonal entries of $A_0 Y A_0 \equiv 0$ shows that $(A_0 Y A_0)_{1,1} = -u t(y_{23} + y_{32}) \equiv 0$, $(A_0 Y A_0)_{2,2} = -u s(y_{13} + y_{31}) \equiv 0$, and $(A_0 Y A_0)_{3,3} = +s t(y_{12} + y_{21}) \equiv 0$, so $y_{ji} = -y_{ij}$ for all $i \neq j$ without dividing by $2$. Writing $y_{12} = \alpha_{12} s + \beta_{12} t$, $y_{13} = \alpha_{13} u + \beta_{13} s$, and $y_{23} = \alpha_{23} u + \beta_{23} t$, we expand $(A_0 Y A_0)_{1,2} = u(-u y_{12} - t y_{13} + s y_{23}) \equiv 0$; dividing by $u$ shows that $(\alpha_{23} - \alpha_{12}) u s - (\beta_{12} + \alpha_{13}) u t + (\beta_{23} - \beta_{13}) s t \equiv 0$, so $\alpha_{23} = \alpha_{12}$, $\alpha_{13} = -\beta_{12}$, and $\beta_{23} = \beta_{13}$. With $\mathbf{w} := (-\beta_{12}, \alpha_{12}, \beta_{13})^T$, we have $Y = k \mathbf{w}^T - \mathbf{w} k^T$ and hence $X = (\mathbf{a} - \mathbf{w}) k^T + k \mathbf{w}^T$.

Applying this decomposition to $P_{12} = \mathbf{a}' k^T + k \mathbf{w}^T$, note that column $10$ equals $k$ in rows $\{1, 2, 3\}$ and vanishes in rows $\{7, \dots, c\}$. Subtracting multiples of column $10$ from columns $\{4, 5, 6\}$ removes $k \mathbf{w}^T$ from $P_{12}$ while modifying only rows $\{4, 5, 6\}$. If $\gamma \neq 0$, then row $7$ equals $\gamma k^T$ in columns $\{4, 5, 6\}$ and vanishes in columns $\{7, \dots, b\}$, so subtracting multiples of row $7$ from rows $\{1, 2, 3\}$ removes $\mathbf{a}' k^T$; then rows $\{4, 5, 6, 7\}$ and columns $\{1, 2, 3, 10\}$ form a $(4, 4)$-compression of size $8 < 10$, a contradiction. If $\gamma = 0$, then row $7$ is supported inside columns $\{1, 2, 3\}$; a row operation on rows $\{1, 2, 3\}$ eliminates $\mathbf{a}' k^T$ from two of rows $\{1, 2, 3\}$, so rows $\{4, 5, 6\}$, the single remaining row of $\{1, 2, 3\}$, and columns $\{1, 2, 3, 10\}$ again form a $(4, 4)$-compression of size $8 < 10$, a contradiction.

\emph{Branch 2 ($Q$ admits only $(0, 4)$-compressions).} Deleting zero columns leaves $Q \subseteq \Mat_{6 \times 4}(\overline{F})$ with $\dim Q \le 3$, $\crk(Q) = 3$, $\ncrk(Q) = 4$, $d_Q = 6$, and no $(3, 1)$-compression. Pick $A_Q \in Q$ of rank $3$ and write $Q(x, y, z) = \bigl(\begin{smallmatrix} x I_3 + P_Q(y, z) & Q_Q(y, z) \\ R_Q(y, z) & 0_{3 \times 1} \end{smallmatrix}\bigr)$, where $Q_Q$ is $3 \times 1$, $R_Q$ is $3 \times 3$, and $R_Q Q_Q \equiv 0$, $R_Q P_Q Q_Q \equiv 0$ by Lemma~\ref{lem:higher-id}(1). We have $Q_Q \not\equiv 0$, since otherwise $\ncrk(Q) \le 3$. Because $Q_Q$ consists of $3$ linear forms in the $2$ variables $(y, z)$, conjugation on rows and columns $\{1, 2, 3\}$ (preserving $I_3$) puts $Q_Q$ in the form $(y, 0, 0)^T$ or $(y, z, 0)^T$:
\begin{itemize}[leftmargin=2em]
  \item If $Q_Q = (y, 0, 0)^T$, then $R_Q Q_Q \equiv 0$ implies that column $1$ of $R_Q$ vanishes; let $R'_Q$ be the remaining $3 \times 2$ submatrix in columns $\{2, 3\}$. If $\crk(R'_Q) = 2$, then $R'_Q$ is generically injective and $R_Q P_Q Q_Q \equiv 0$ implies $p_{2,1} = p_{3,1} \equiv 0$, so row $1$ and columns $\{2, 3\}$ form a $(1, 2)$-compression of $Q$ of size $3 < 4$, impossible. If $\crk(R'_Q) \le 1$, then either $\dim \mathrm{span}\{\im R'_Q\} \le 1$, giving $d_Q \le 4 < 6$, or $R'_Q$ has only one nonzero column in the two variables $(y, z)$, whose column span has dimension at most $2$ and gives $d_Q \le 3 + 2 = 5 < 6$. Both cases contradict $d_Q = 6$.
  \item If $Q_Q = (y, z, 0)^T$, then $R_Q Q_Q \equiv 0$ implies that every row of $R_Q$ in columns $\{1, 2\}$ is a scalar multiple of $(z, -y)$ in $\overline{F}[y, z]$. After row operations on $\{4, 5, 6\}$, row $4$ is $(\beta z, -\beta y, \ell_4)$ while rows $\{5, 6\}$ are $(0, 0, \ell_5)$ and $(0, 0, \ell_6)$. Since $d_Q = 6$, $(\ell_5, \ell_6) \not\equiv (0, 0)$, so $R_Q P_Q Q_Q \equiv 0$ on rows $\{5, 6\}$ gives $(p_{3,1}, p_{3,2})(y, z)^T \equiv 0$, whence $(p_{3,1}, p_{3,2}) = \eta(z, -y)$ for some $\eta \in \overline{F}$. A row operation on rows $\{3, 4\}$ eliminates columns $\{1, 2\}$ from one of $\{3, 4\}$ without altering column $4$, which vanishes in rows $3$ and $4$. Then rows $\{1, 2\}$, the remaining row of $\{3, 4\}$, and column $3$ form a $(3, 1)$-compression of $Q$, contradicting that $Q$ admits only $(0, 4)$-compressions. \qedhere
\end{itemize}
\end{proof}

\subsection*{Open questions}
Three problems remain open.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item What is the true asymptotic order of the defect $\Delta(r) = 2r - M(r)$? For the Derksen--Makam exterior spaces $X(p, 2p+1)$ of commutative rank $r = \binom{2p}{p}$, the defect $2r - \ncrk(X(p, 2p+1)) = \binom{2p}{p}/(p + 1)$ equals the $p$-th Catalan number $C_p = \Theta(r/\log r)$, so $\Delta(r) = O(r/\log r)$. Theorem~\ref{thm:log-gap}(3) shows that $\Delta(r)$ grows faster than any fixed product of iterated logarithms, leaving open whether $\Delta(r)$ grows polynomially as $r^{\Omega(1)}$ or matches the Catalan order $\Theta(r/\log r)$. Added: the defect grows polynomially; $\Delta(r) \ge \frac{3}{4}\, r^{1/4}$ for every $r \ge 1$ by~\cite[Theorem~1.1]{Tom26g}, and $\Delta(r) \ge \frac{1}{2}\, r^{39/100}$ for every $r \ge 1$ by~\cite{Tom26h}.
  \item Does every $4$-dimensional matrix space satisfy $\ncrk(L) \le \frac{3}{2}\crk(L)$, i.e., $\alpha_F(4) = \frac{3}{2}$? Theorem~\ref{thm:dim-bounds}(4) narrows $\alpha_F(4)$ to $[\frac{3}{2}, \frac{5}{3}]$ and eliminates $\ncrk(L) = 10$ at $(m, r) = (4, 6)$; more broadly, one may ask whether $\alpha_F(m) = 2 - 1/\lceil m/2 \rceil$ holds for every dimension $m \ge 1$. Added: the upper bound $\frac{5}{3}$ was improved to $\frac{160}{97}$~\cite{Tom26d} and to $\frac{259}{162}$~\cite{Tom26e}, the latter together with the exact values $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for $0 \le r \le 10$ and $r = 12$. Over fields of characteristic zero, Tyagi~\cite{Tya26} shows $\ncrk(L) \le \frac{2s}{s + 1}\crk(L)$ for every matrix space $L$ of dimension $s$; this gives $\alpha_F(m) = 2 - 1/\lceil m/2 \rceil$ for every odd $m$ in characteristic zero, and $\alpha_F(4) \le \frac{8}{5}$ there.
  \item Over a finite field $\F_q$, Theorem~\ref{thm:tight-2d}(2) gives $\sup_M \PR_{\F_q}(M)/\CR(M) \ge 2^d$, while~\cite[Theorem~1.1]{MZ26} bounds the ratio from above by $2^d + O_d(q^{-1})$. Is the $O_d(q^{-1})$ additive term genuinely required for $d \ge 2$ when $q$ is small? Added: for $\CR(M) \le q$ no additive term is needed; see~\cite[Theorem~1.3]{Tom26d}, which also halves the leading $1/q$ coefficient of the error term of~\cite[Lemma~5.6]{MZ26}.
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}